\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,headheight=16pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{amsmath,amssymb,amsthm,newtxtext,newtxmath}
\makeatletter
\def\SourceSansPro@scale{.94}
\makeatother

\usepackage{xcolor,graphicx,enumitem,booktabs,titlesec,fancyhdr,microtype,needspace,placeins}
\usepackage[font={small,sf},labelfont=bf,justification=raggedright,singlelinecheck=false]{caption}
\definecolor{ink}{HTML}{182D3D}
\definecolor{accent}{HTML}{006465}
\definecolor{grey}{HTML}{455C68}
\usepackage{hyperref}
\hypersetup{colorlinks,linkcolor=accent,urlcolor=accent,citecolor=accent,
pdftitle={NP-completeness of HP folding on the triangular and face-centered cubic lattices},
pdfauthor={Serafim Batzoglou},
pdfsubject={Computational complexity of hydrophobic-polar lattice folding},
pdfkeywords={NP-completeness, protein folding, triangular lattice, FCC lattice, Lean}}
\setlist{leftmargin=1.6em,itemsep=3pt,topsep=3pt,parsep=0pt}
\setlist[enumerate]{label=\textcolor{accent}{\sffamily\bfseries\arabic*.}}
\setlist[itemize]{label=\textcolor{accent}{\small\textbullet}}
\titleformat{\section}{\sffamily\Large\bfseries\color{ink}}{\color{accent}\thesection}{.65em}{}
\titleformat{\subsection}{\sffamily\large\bfseries\color{accent}}{\thesubsection}{.6em}{}
\titleformat{\subsubsection}{\sffamily\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{13pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt}{3pt}
\titlespacing*{\subsubsection}{0pt}{7pt}{2pt}
\fancypagestyle{start}{\fancyhead{}}
\newcommand{\diagram}[2]{\begin{figure}[!htb]\centering
\includegraphics[width=.96\linewidth]{figures/#1.pdf}\par
\caption{#2}\label{fig:#1}\end{figure}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\secref}[1]{Section~\ref{#1}}
\begin{document}
\thispagestyle{start}
{\sffamily\bfseries\fontsize{23}{25}\selectfont\color{ink}
NP-completeness of HP folding on the\\
triangular and face-centered cubic lattices\par}
\smallskip
{\sffamily\fontsize{15}{18}\selectfont\color{ink}Serafim Batzoglou\par}
{\sffamily\small\color{grey}Proofs, Lean formalizations and manuscript by
\textbf{GPT 6.3 Astra} in \textbf{OpenAI Codex}.\\
\hyperref[sec:ai]{AI contribution and recorded time, p.~\pageref*{sec:ai}}\par}
\medskip
\textbf{\color{accent}Abstract.}
We prove that the threshold problem for a single hydrophobic--polar
chain with free ends is NP-complete on the planar triangular lattice
and on the three-dimensional face-centered cubic lattice. In both
reductions, equality in a contact bound determines a solid set of
hydrophobic sites and constrains the polar sites immediately outside it.
In the plane we encode 3-Partition on one side of a regular hexagon.
Successive passes along that side realize any ordering of the items
without crossing the chain. On the face-centered cubic lattice a sharp
inequality for marked boundary edges forces an octahedron. Each of
its six tips admits exactly four alternating paths of each size used
to encode an edge of a graph. This gives a reduction from six-colorability
even when all consecutive hydrophobic pairs lie in one initial run
and at most three positive polar gap lengths occur per instance.
We give constructive proofs and describe the scope of their Lean verification.
\par\smallskip{\color{accent}\hrule}
\section{The two lattice problems}\label{intro}
Both lattices considered here contain triangles. Residues separated
by two steps can therefore form a contact, and the parity of their
positions along the chain no longer rules this out. We will force
the shape of a hydrophobic cluster and use the order in which the
chain can enter and leave that cluster to encode a discrete choice.

\subsection{Problem and results}
A linear hydrophobic--polar (HP) chain is a word \(w\) over
\(\{H,P\}\), given explicitly. A fold assigns a distinct lattice site
\(x_i\) to each letter, with \(x_i\) adjacent to \(x_{i+1}\).
A contact is a pair \(i+1<j\) with \(w_i=w_j=H\) and adjacent sites
\(x_i,x_j\). The score is the number of contacts. The decision problem
asks whether some fold has score at least \(T\), where \(T\) is a signed
integer given in binary.
Both ends are free. There are no fixed sites, prescribed directions,
extra residues or side chains.

We use the following two infinite lattices.
\begin{itemize}
\item The triangular lattice has vertex set \(\mathbb Z^2\) and steps
\(\pm(1,0),\pm(0,1),\pm(1,1)\). Unit basis vectors at \(120^\circ\)
give the usual Euclidean realization.
\item The face-centered cubic (FCC) lattice has vertex set
\(\Lambda=\{(x,y,z)\in\mathbb Z^3:x+y+z\equiv0\pmod2\}\).
Its twelve steps are the signed permutations of \((1,1,0)\).
Equivalently, two sites are adjacent at squared distance two.
\end{itemize}

\begin{theorem}\label{thm:main}
The HP decision problem is NP-complete under polynomial-time
many-one reductions on each of these lattices.
On FCC it remains NP-complete on words of the form
\[
   H^a (P^{t_1}H)\cdots(P^{t_g}H),\qquad
   a\ge1,\quad g\ge0,\quad t_i\in\{1,L_s,L_b\},\quad 1<L_s<L_b .
\]
The two lengths may depend on the instance. The input supplies only
the word and the threshold.
\end{theorem}

\begin{proof}[Membership in NP]
For a nonempty word translate the first
site to the origin and record one direction per subsequent letter.
The coordinates have magnitude at most the word length. Testing all
pairs checks injectivity and determines the score in polynomial time.
The empty word has score zero. One can also check the FCC restriction
by scanning the runs and counting distinct lengths greater than one.
Thus the restricted result holds both on the indicated domain and for
the language that rejects words outside it.
\end{proof}

\begin{corollary}\label{cor:opt}
Computing the maximum score or producing an optimal fold is NP-hard
on each lattice, including under the FCC restriction.
\end{corollary}
\begin{proof}
A straight walk supplies a fold and the number of pairs bounds the
score. One optimum-value query and a comparison decide the threshold
problem. For the search version take the output fold in the same
direction encoding as the certificate. Scoring it gives the optimum
in polynomial time.
\end{proof}

\subsection{Earlier work}
Dill~\cite{dill} studied the role of hydrophobicity in protein folding.
Lau and Dill~\cite{lau} used a binary lattice model to study the
relation between sequences and conformations. Agarwala et al.~\cite{agarwala}
studied approximation by local folding rules on triangular lattices.
Backofen~\cite{backofen} gave a polynomial-time upper bound on the
number of contacts on FCC. Our reduction needs a bound whose equality
case determines both the shape and the locations of particular bonds.
Crescenzi et al.~\cite{crescenzi} proved hardness on the square
lattice by encoding a Hamiltonian path through comparisons of strands.
Berger and Leighton~\cite{berger} forced a filled cube on the simple
cubic lattice and used the available exits on its surface to encode
packing. The triangular case of Theorem~\ref{thm:main} answers the
planar question in Open Problem 9.5 of Demaine and
O'Rourke~\cite{demaine}. The three-dimensional part of that open problem uses the term
\emph{tetrahedral lattice}. Our result applies specifically to
the twelve-neighbor FCC graph defined above.

\subsection{Why the boundary matters}
Let \(X\) be the set of H sites and \(h=|X|\). Write \(\delta(X)\)
for the number of lattice edges with exactly one endpoint in \(X\),
and \(c(w)\) for the number of consecutive HH pairs in the word.
On a lattice of degree \(\Delta\), counting incidences at H sites gives
\begin{equation*}
  \operatorname{score}=\frac{\Delta h-\delta(X)}{2}-c(w).
\end{equation*}
The word fixes \(h\) and \(c(w)\). A threshold can therefore constrain
the shape of \(X\). The difficulty is that a shape alone says little
about the order in which a single chain visits its sites.

For the words constructed here, mark every backbone edge joining
different letter types.
Every such edge crosses the boundary of \(X\). Its endpoints use a
boundary H site and an exterior P site. In our constructions the counts
of distinct marked endpoints almost determine how the chain runs along
that boundary. Write \(A(k)=H(PH)^{k-1}\) for an alternating block
with \(k\) H's. Its internal P's must each occupy an exterior site
shared by two boundary H's.

In the plane, the best possible edge count at a chosen size forces a
regular hexagon. The marked letters exhaust two concentric cycles.
Alternating blocks become intervals. We encode numbers by their widths
and use repeated passes to allow a permutation of those intervals.
Sections~\ref{tri} and~\ref{plane} prove the triangular case.

On FCC a point inside a flat octahedral facet already has three
outward steps. Two incident P's alone cannot force it to an edge.
We bound a combination of the edge boundary and the number
of marked endpoints. At equality, the end sites available to short
alternating paths encode a color. Section~\ref{fcc} gives the reduction.
Sections~\ref{rigid}--\ref{routes} prove its geometric ingredients.
We reuse local parameters such as \(n\) in the two reductions.
Section~\ref{verification} describes the formal proofs and their scope.

\FloatBarrier
\Needspace{8\baselineskip}
\section{Encoding a partition on one side of a hexagon}\label{tri}
We reduce from unary 3-Partition, which is NP-complete by the
strong NP-completeness theorem of Garey and Johnson~\cite{gj,gjbook}.
An instance has \(s=3m\) positive integers \(a_j\), with \(m\ge1\),
\(\sum a_j=mB\) and \(B/4<a_j<B/2\). We ask for \(m\)
triples of sum \(B\).

We may check all input conditions in polynomial time and send invalid
instances to the empty word with threshold \(1\).

The intended H set is the regular hexagon
\[
 D_n=\{(x,y):0\le x,y\le 2n,\ |x-y|\le n\}.
\]
Call the sites of \(D_n\) black and the sites outside it white.
The top side runs from \((0,0)\) to \((n,0)\), with \(W_i=(i,-1)\)
on the line just above it. A white site with just one black neighbor
is \emph{private} to that neighbor. In particular, \(W_{-1}\) and
\(W_n\) are private to the two top corners. Three alternating blocks occupy alternate sides, forcing an interval on another
side for the items. A sequence of P runs of bounded length
subdivides that interval into bins (Figure~\ref{fig:frame}). The main planar difficulty
is joining the item blocks in a prescribed chain order when
their spatial order is unknown. We make repeated passes instead.
Each pass adds one item. This creates nested paths inside and
outside the boundary that admit prescribed lengths.

\diagram{frame}{Three alternating blocks cover alternate sides of the hexagon. In the enlarged top side each P run bounds a bin. Lengths are schematic.}

\subsection{The word and target}

The number of visits depends only on \(s\). The first \(s\) passes
use \(\sum_{j=1}^s(2j-1)=s^2\) visits, with an extra pass of \(s\)
visits for even \(s\). Including one visit between successive passes
and two end visits gives
\[
  v=s^2+s+1+(s+1)[s\text{ even}],\qquad b=2v-2 ,
\]
where brackets denote an indicator. Set
\[
\begin{aligned}
 z&=1024(b+1)(mB+1), &r&=z^2, &U&=z^3,\\
 M&=UmB+(b-s+1)r+2m, &L&=2M^6, &n&=M^{10},\\
 F&=UB+10(b+1)r, &Q&=4M, &G&=n-1-M.
\end{aligned}
\]
The intended hexagon has \(h=3n(n+1)+1\) sites.
Put \(R=h-6n-(b/2)L\). We record a few size comparisons.
Since \(z>10m(b+1)+2m\), we have \(r\ge 2b^2+5\) and
\[
  U>m\big(10(b+1)r+2\big),\qquad
  F\le 2UB\le 2M,\qquad \max(F,Q)<n/10 .
\]
Also \(b\le M\), so \((b/2)L\le M^7<h-6n\). Thus \(R>0\)
and all lengths below are positive integers.

We call the second line below the frame, the repeated \(HH\)
pairs its dimers, and the block of width \(G\) its long block.
The following lines concatenate in order, without any unlisted
letters. Each P power counts sites including the P's adjacent to H.
\[
\begin{aligned}
 &P\,A(n+1)\,P^2 A(n-1)\,P^2 A(n+1)\\
 &\quad (P^F HH)^{m-1}\,P^F\,H A(G-1)\\
 &\quad P^2 A(n+1)\,P^2 A(n-2)\,P^2 H\\
 &\quad H^R\, V_1 H^L V_2 H^L\cdots H^L V_v\, P .
\end{aligned}
\]
A visit of widths \(w,w'\) spells \(V_i=A(w)P^q A(w')\).
For the initial visit \(q=2\), and otherwise \(q=Q\).
The complete visit prescription is as follows.

\begin{itemize}
\item Start with widths \(1,r\). Ordinary visits have widths \(r,r\).
\item For pass \(j=1,\ldots,s\), take \(j-1\) ordinary visits,
  one visit of widths \(Ua_j,r\), and \(j-1\) ordinary visits.
  If \(s\) is even add a final pass of \(s\) ordinary visits.
  Put one ordinary visit between consecutive passes.
\item End with a visit of widths \(r,r+1\).
\end{itemize}

There is no information from a proposed solution in this word.
Call a letter marked when its immediate predecessor or successor
in the word is of the other type.
Among the \(2v=b+2\) visit blocks, the \(s\) item blocks
contribute \(UmB\) H's, the initial width-one block contributes
one, and the remaining \(b-s+1\) blocks contribute \(r\) each
plus one extra H in the final block. This totals \(M-2(m-1)\). With the \(m-1\)
frame dimers they occupy \(M\) sites. The three \(A(n+1)\)'s,
\(A(n-1)\), \(A(n-2)\), the lone H just before \(H^R\), and
\(H A(G-1)\) bring this total to \(6n\). Each of those \(6n\)
H's has a P backbone neighbor, and no H among the \(R+(b/2)L\)
others does. Hence the H count is \(h\).

Count P sites that have a backbone H neighbor by assigning them
to the preceding or following block. The P runs between blocks
have length at least two, so the two ends are distinct. A block
\(A(k)\) with external P on both ends contributes \(k+1\)
marked P's. Exactly six blocks have this form, the three full
sides, the two fillers of widths \(n-1,n-2\), and the final
block of the final visit. Each other alternating block has one
external P and contributes its width. The lone H, each dimer
and \(H A(G-1)\) also contribute exactly their H counts.
Thus the marked P count is \(6n+6\).

There are \(m\) covalent HH pairs in the dimers and the block
of width \(G\) together. The interior traversals supply
\(R+1+(b/2)(L+1)\) more. Set
\[
       T=3h-6n-3-\left[m+R+1+(b/2)(L+1)\right].
\]
Since \(b=O(s^2)\), the parameter \(n\) is polynomial in the unary
input length. There are \(h\) H's, fewer than \(h\) internal P's
in alternating blocks, and \(O(m+v)\) additional P runs of length
at most \(4M\). Thus one can write the explicit word of length
\(O(n^2)\) and the binary threshold in polynomial time. The large
exponents separate the lengths used by the different paths.

\begin{proposition}[Triangular reduction]\label{prop:partition}
The word constructed above has a fold of score at least \(T\) if
and only if the input items admit a partition into triples of sum \(B\).
In the affirmative case the maximum score equals \(T\).
\end{proposition}
We prove the two implications in turn. Section~\ref{plane}
supplies the geometric lemmas used in the proof.

\subsection{A qualifying fold gives a partition}

By Lemmas~\ref{lem:edge} and~\ref{lem:saturation}, a fold
meeting \(T\) must attain the maximum induced H edge count.
Its H's fill the hexagon \(D_n\), its marked sites exhaust both
boundary cycles and its three full blocks cover alternate sides.
The other three intervals have length \(n-1\). The two filler
blocks of lengths \(n-1,n-2\) take different intervals, leaving
only a singleton outside the remaining interval. Every block
of width at least two yet to be placed must therefore be in
the remaining interval. This includes all items, all dimers
and the block of width \(G\).

The latter block is followed by \(P^2\) and a full side.
The private white of that side's starting corner must be the
P next to this corner, since the other P at the corner is
internal to the alternating block. The other P of the pair is
a white-cycle neighbor of this private white. On the side of the
occupied full block the neighbor is already used by its first
internal P. On the other side the white has only the corner
and the next boundary H as black neighbors. Hence the width-\(G\)
block ends exactly at the last available site next to that corner.

By symmetry take the remaining interval to be the open top side,
with this occupied end at \(x=n-1\). The width-\(G\) block
occupies \(M+1,\ldots,n-1\), leaving \(1,\ldots,M\).
The full side just before the frame must end at \(x=0,y=0\).
Indeed its endpoint is a corner and the first frame run gives
a walk of \(F+1\) steps to an H in \(1,\ldots,M+1\). Every
other corner has distance at least \(n-M-1>F+1\).

Let \(d_0=0,\ d_m=M+1\) and let \(d_j\) be the smaller
coordinate in the \(j\)-th dimer in \textbf{word order}, for
\(0<j<m\). Each frame run connects endpoints of coordinate
difference at most \(F+1\). Allowing either dimer orientation,
\[
                    d_j-d_{j-1}\le F+2 .
\]
The sum of these \(m\) increments is \(M+1\). Since
\(U>m(10(b+1)r+2)\), we have \(M+1>(m-1)(F+2)\).
Thus every increment is positive. This forces the chosen
order of the separators along the side.

Every item is a consecutive block of width \(Ua_j\) and cannot
straddle a separator. Each intervening bin has at most
\(F+2<U(B+1)\) sites. Its assigned item sum is an integer at
most \(B\). The sums total \(mB\), so all are exactly \(B\).
The promised item inequalities make every bin a triple.
This argument applies to arbitrary qualifying folds, irrespective
of how any of their interior or exterior connections run.

\subsection{A partition gives a fold}

Place the three full side blocks in word order on the bottom,
left and upper right sides. More precisely, start at the private
white of \((2n,2n)\) and go along the boundary to \((n,2n)\),
then via the first filler on the open side to \((0,n)\) and
along the next full side to \((0,0)\). After the frame take
the next full side from \((n,0)\) to
\((2n,n)\), then the second filler along \(x=2n\) through
\((2n,2n-2)\). The lone H at \((2n,2n-1)\) leads to the interior.
Use shared exterior neighbors within every alternating block
and private whites at the full side ends. Each filler takes the
two whites shared with the neighboring boundary sites at its
ends. The lone H takes the white shared with \((2n,2n)\).
All the displayed \(P^2\)'s here use consecutive white-cycle sites.

On top, put \(H A(G-1)\) at \(M+1,\ldots,n-1\), taking
\(W_{M+1}\) at its start and \(W_{n-1}\) at its end. The
remaining intervening shared whites belong to its alternating
part. Its final white is next to \(W_n\) at the corner.
Order the items spatially in triples according to the given
partition. Use the sweep construction (\S\ref{sweep}) to assign
all visits. Put one dimer between successive triples. The left
and right end stations belong to the first and last bins.
Counting widths fills \(1,\ldots,M\) exactly. The prescribed
white choices use the entire line \(W_0,\ldots,W_M\) once,
including the two whites of every frame dimer and the terminal P.

The interior construction (\S\ref{interior}) applies to the \(b\)
link terminals of the visits, which form a noncrossing matching.
Use its remaining path in reverse to traverse \(R\) interior
sites from the lone H to the first visit at \((1,0)\).
The other paths each give the \(L\) interior H sites specified
between visits. The exterior construction (\S\ref{outside}) gives
disjoint P paths of exactly the required lengths for both the
frame and all visits. The separate portions meet only at their
intended joints. Reading in word order now gives one self-avoiding
walk, filling \(D_n\) with H. The induced edge count minus the
covalent count is exactly \(T\). The induced edge bound also rules
out a higher score. This proves Proposition~\ref{prop:partition}
subject to the constructions below.

\FloatBarrier
\Needspace{10\baselineskip}
\section{Boundary saturation and planar routing}\label{plane}
We prove the claims used in \secref{tri}. Only the boundary
argument is needed to recover a partition. For the converse, we
first specify which blocks are paired. We then realize those pairs
by paths that use exactly the numbers of sites fixed in the word.

\FloatBarrier
\Needspace{8\baselineskip}
\subsection{Forcing three sides of the hexagon}\label{hex}
Use the lattice with steps \(\pm(1,0), \pm(0,1), \pm(1,1)\).
For \(n\ge 2\) put \(h=3n(n+1)+1\).

The uniqueness of the regular hexagon at these sizes is known
in the edge-isoperimetric literature~\cite{davoli}. We give the
short counting proof to make the equality conditions explicit.

\begin{lemma}[Hexagonal equality case]\label{lem:edge}
Among all sets of \(h\) sites the largest number
of induced edges is \(3h-6n-3\). The only maximizer up to translation is
\[
    D_n=\{(x,y):0\le x,y\le 2n,\ |x-y|\le n\}.
\]

\end{lemma}
\begin{proof}
A maximizer is connected. Otherwise move a connected component by
translation so that its leftmost column is one unit right of the
rightmost column of the rest. Choose the vertical shift to create
a horizontal edge. No internal edges were lost and at least one
edge was gained.

Consequently each of \(x,y,x-y\) takes all integer values between
its extrema. Write \(a,b,c\) for the numbers of values and let
\(s=a+b+c\). The three families of parallel lines give at most
\(3h-s\) edges by counting along the occupied lines. Translate the
\(x,y\) ranges to start at zero. The enclosing rectangle of \(ab\)
sites loses two opposite triangles where the difference \(x-y\)
exceeds its allowed range. Write \(p,q\) for the numbers of removed
diagonals at the two ends. Then \(p+q=a+b-1-c\).
Both \(p,q\le\min(a,b)-1\) because each of the four sides of the
rectangle is met. Thus the sizes removed are the triangular
numbers \(p(p+1)/2,q(q+1)/2\), giving
\[
 h\le ab-\frac{p(p+1)+q(q+1)}2
 \le ab-\frac{(a+b-c)^2-1}4
 =\frac{s^2-2(a^2+b^2+c^2)+1}{4}
 \le \frac{s^2+3}{12}.
\]
This forces \(s\ge6n+3\), with equality only at
\(a=b=c=2n+1,\ p=q=n\) and with the entire intersection of the
three strips occupied. Conversely this intersection is \(D_n\)
and has \(h\) points and no gaps in any occupied line.
\end{proof}

\subsubsection{The two boundary cycles}

The sites of \(D_n\) with a neighbor outside form a cycle of
\(6n\) sites. They are the sides of the hexagon. The six corners
in cyclic order are
\[
 (0,0),\ (n,0),\ (2n,n),\ (2n,2n),\ (n,2n),\ (0,n).
\]
The neighboring exterior sites are the next cycle of \(6n+6\)
sites. Each consecutive pair of boundary sites has one common
exterior neighbor. Each corner has one additional private
exterior neighbor. There are no other mixed incidences or
additional edges within either cycle. Indeed, for the top side
the shared neighbor of \((i,0),(i+1,0)\) is \(W_i=(i,-1)\)
for \(0\le i<n\). The private neighbors at the ends are
\(W_{-1},W_n\). Rotation through 60 degrees about \((n,n)\)
gives the other sides, with agreement at each corner.

\begin{lemma}[Saturation]\label{lem:saturation}
Take a word with \(h\) H's. Call a letter
marked if it has a backbone neighbor of the other type. Suppose
there are \(6n\) marked H's and \(6n+6\) marked P's. If a fold
attains the maximum induced H edge count, all marked H's occupy
the inner cycle and all marked P's occupy the exterior cycle.
Each private exterior site must have a backbone edge to its corner.
The H's in any alternating block of marked H's occupy consecutive
sites of the inner cycle. Three disjoint such blocks of width \(n+1\)
occupy alternate full sides.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:edge} we can translate the H set to \(D_n\).
Every marked H lies on its boundary and every marked P on the
exterior cycle. The counts and injectivity give both bijections.
A private white is therefore occupied by a P with a backbone H
neighbor, necessarily its unique black neighbor.

A block \(A(k)=H(PH)^{k-1}\) of marked H's is therefore a
consecutive interval of \(k\) sites along the inner cycle.
Each internal P needs a common exterior neighbor of its two
H neighbors. These H's are consecutive on the cycle, and
injectivity prevents any reversal. No corner can be strictly
inside this interval. Such a corner would use both its backbone
edges on shared neighbors and could not serve its private one.
In particular \(A(n+1)\) must cover exactly a full side including
its two corners. Three disjoint such blocks force alternate
sides, leaving precisely three intervals of length \(n-1\).

A pair of consecutive marked H's connected by an HH step also
occupies consecutive sites of the inner cycle. Hence the chain
block \(H A(k-1)\), if all its H's are marked, is an interval
of \(k\) sites as well. The same applies to \(HH\). This last
observation concerns sites along the cycle, independently of
which of the neighboring P sites each endpoint uses.
\end{proof}

\FloatBarrier
\Needspace{8\baselineskip}
\subsection{Noncrossing visits in any item order}\label{sweep}
Consider a segment along the top boundary of the hexagon. There
will be one station for each of \(s\) items, arranged in \textbf{any}
left-to-right order, and two more stations at the left and right
ends. Each station is a contiguous group of blocks. The choice of
permutation is made by the fold.

A \emph{visit} consists of two blocks joined by a P run. Each block
is \(A(w)=H(PH)^{w-1}\) and has width \(w\). Between the second
block of a visit and the first of the next visit we insert \(L\)
H's, to be placed strictly inside the hexagon. Each such interior
connection is called a link. The visit joins and these links use
opposite sides of the boundary.

Use the fixed list of \secref{tri}. The special visit on pass \(j\)
is the one with widths \(Ua_j,r\). There are an odd number of passes.
Exactly \(b=2v-2\) block ends are incident to interior links. The last block has an exterior P on
both sides in the word. All other blocks here have one exterior P
and one H connection, including the connection to the initial visit
from the long traversal of the remaining hexagon.

\subsubsection{Assigning visits to stations}

Pass \(j\) travels rightwards for odd \(j\) and leftwards for
even \(j\). On pass \(j\le s\) visit each of the active stations
\(1,\ldots,j\) exactly once in spatial order along this direction.
Use the special visit at \(j\). If \(t\) earlier stations precede
it on the pass, put \(j-1-t\) ordinary visits at the departure
end before visiting the active stations and \(t\) at the arrival
end afterwards. The order in the word is now precisely the
fixed list. An extra last pass visits all stations once in spatial
order. The initial and final visits belong to the left and right
ends respectively. The visit between passes belongs to the end
where the direction changes.

At an item station, the first visit creates the innermost pair
of blocks. Each later visit puts one new block on either side
of all old ones there. In each pair the first block is on the side
from which the pass arrives and the second is on the departure
side. At the left end, place all its blocks in chronological order
from left to right. At the right end, place all its blocks in
chronological order from right to left. Thus at either end each
new block is closer to the item stations. Figure~\ref{fig:match}
shows how the chain visits three items in a nontrivial spatial order.

\diagram{match}{The item stations in spatial order $3,1,2$. Each point denotes one alternating block. Reading the numbers in order traces a single chain. The arcs on each side of the line are disjoint.}

\subsubsection{Two noncrossing matchings}

On one side of the line, the P joins are nested within an item
station or use consecutive blocks at an end. No two have interlaced
endpoints. On the other side the H links also have no interlaced
endpoints. Here is a detailed argument for the latter property.

At either end the links between consecutive visits there join
adjacent blocks, so they cannot interlace anything. All other
links join successive stations on a pass, including the links
between the active stations and the two ends. On any one pass
these intervals are disjoint. On a later pass all the previously
active stations are still active. In each old gap between
successive stations there may be new stations. The new block
of the left station facing this gap is farther right than its
previous block facing the gap. The new block of the right station
facing it is farther left. At an end station these inequalities
follow from the chronological order, with separate arrival and
departure blocks because a turn uses at least one visit. Thus all
later links across this old gap or its subdivisions lie strictly
inside the interval of the old link. This proves noncrossing.

\subsubsection{Choosing the physical ends}

Use top-side notation \(W_i=(i,-1)\). Suppose the last block
of the word occupies sites \(c,\ldots,d\). Blocks entirely to
the left of \(c\) use a P \textbf{on their left} and the H connection
at their rightmost H site. Blocks to the right of
\(d\) use a P on their right and the H connection at their
leftmost H. For a block occupying \(u,\ldots,w\), the left P is
\(W_{u-1}\) and the right P is \(W_w\). Internal single P's use
all the intervening whites \(W_u,\ldots,W_{w-1}\). The last
block itself receives the P from its partner on the right, ends
with the terminal P on its left, and has no interior connection.
Orient every traversal accordingly. The order of the chosen sites
for either matching agrees with the spatial block order, even
when a block is traversed backwards.

In the reduction every frame separator occurs between item
stations, before the final block in spatial order. A separator
occupying \(i,i+1\) uses \(W_{i-1},W_i\), so this convention
leaves no conflict. The initial visit uses the P sites \(W_0,W_1\).
Except for these two sites the distance in the horizontal coordinate
between paired P sites is at least \(r\), because the widths
between their selected left ends or right ends include at least
one full block of width at least \(r\).

The interior terminals obey the hypotheses of the interior lemma (\S\ref{interior}).
The first block at \(x=1\) belongs to the long remaining traversal.
Before the last block of the word, the other H terminals are
at right ends of blocks of width at least \(r\). After it, they
are at left ends of blocks of width \(r\), with a separating
block of width \(r+1\) at the change. Thus \(x_i\ge 1+ir\).
The rightmost block in space is an ordinary-width block at
the right end. There is a turn there before the final visit
for \(s\ge3\), so it lies strictly to the right of the final
block. Its H terminal is \(Y=M-r+1\), odd because \(M,r\) are
even. We choose \(r\ge2b^2+5\).

\FloatBarrier
\Needspace{8\baselineskip}
\subsection{Equal-length paths inside the hexagon}\label{interior}
Use integer coordinates with steps \(\pm(1,0),\pm(0,1),\pm(1,1)\).
The solid hexagon of radius \(n\) has \(0\le x,y\le 2n\),
\(|x-y|\le n\). The top side is \(y=0,\ 0\le x\le n\).
Coordinates increase downwards. Only sites in the strict interior
are available, apart from specified boundary terminals.

\begin{lemma}[Interior paths]\label{lem:inside}
Place \(b\) terminals at \((x_i,0)\) with increasing
integer coordinates \(2\le x_1<\cdots<x_b=Y\), where \(b\ge2\)
is even and \(Y\) is odd. Let \(C=2b^2+5\) and assume
\(x_i\ge 1+iC\). Choose any noncrossing perfect matching of the
terminals. Put \(M\ge\max(10,Y)\), \(L=2M^6\), \(n\ge M^{10}\).
There is a disjoint path system using exactly \(L\) interior
sites for each matched pair. A final path from \((1,0)\) to
\((2n,2n-1)\) uses all remaining interior sites. In particular,
all lengths in the input word can be fixed before learning the
matching or the terminal positions.
\end{lemma}
\begin{proof}
We first adjust the columns of the terminals. We then assign
each matched pair a region with exactly the required area, and
finally traverse the complement.

\subsubsection{Shapes under the matching}

A matched interval from index \(i\) to \(j\) has size
\(k=(j-i+1)/2\). These intervals are disjoint or nested, and
each interval contains every mate of its indices. Assign it
the horizontal range
\[
    [a_i,z_j]=[2+(i-1)C+2k^2,\ 1+jC],\qquad
    w_k=2k(C-k).
\]
Thus an opening terminal targets the leftmost column of its
own interval and a closing terminal targets the rightmost.
Each target \(t_i\) lies in slot \([2+(i-1)C,1+iC]\).
The assigned ranges are strictly nested for contained intervals.
Widths are even. A maximal interval starts at an even column.
A direct child's starting column differs from its parent's
by an odd number, since complete preceding children use an
even number of slots and \(C\) is odd.

\subsubsection{Two-row adjustment}

In the rectangle \(2\le x\le Y,\ 1\le y\le 2b\) send one path
from each terminal vertically into the rectangle. In band \(i\)
of two rows, move path \(i\) from \(x_i\) to \(t_i\).
Keep every other path at its current horizontal coordinate
between entry and exit of the band. Use vertical edges between
bands. At the entrance to each band the current columns
\(p_1,\ldots,p_b\) are increasing, with \(p_b=Y\), since the
last path moves only in the last band. Set \(p_0=1\).
Give path \(s\) the entire two-row strip from \(p_{s-1}+1\)
through \(p_s\). Its desired exit is in that strip, including
when \(s=i\), because the preceding paths have already moved.

In any such strip \([u,v]\), enter at top \(v\) and exit at
bottom \(q\in[u,v]\). For \(j=v,v-1,\ldots,q+1\) take top \(j\),
bottom \(j\), then use the diagonal to top \(j-1\). From top
\(q\) finish the top row leftwards to \(u\), then the bottom
row rightwards to \(q\). This visits every strip site once.
Figure~\ref{fig:columns} illustrates the strip traversal and the
nested regions used below. Each resulting arm has even size. Write \(A_I\) for the total
number of band sites given to all arms whose indices lie in
interval \(I\). In particular \(A_I\le2bY\le 2M^2\).

\diagram{columns}{Schematic lattice coordinates. The two-row path shifts a terminal to the left. In the nested example the outer path fills every column below the inner path. Profile changes occur on the side opposite a connection.}

\subsubsection{Exact area and vertical paths}

Starting just below the bands, assign to interval \(I\) of size
\(k\) a region of \(kL-A_I\) sites on its range. Take
\[
 h_I=\lfloor(kL-A_I)/w_k\rfloor
\]
complete rows, then the rightmost \(r_I=(kL-A_I)\bmod w_k\)
sites of the next row. Both \(w_k\) and \(r_I\) are even.
The depths are positive. A parent's shortest column exceeds
every child's longest. Indeed the nominal depth \(kL/w_k\)
is \(L/[2(C-k)]\), increasing by at least \(L/(2C^2)\)
per size increment. Since \(C\le M\), this exceeds \(2M^2+2\),
covering all adjustments and rounding. All columns lie strictly
inside the hexagon, since \(Y\le M\) and \(2b+bL<n\).

Give the arc for \(I\) its region minus its direct children's
regions. In each column this is a nonempty vertical interval.
Traverse the columns in increasing order, going down the first,
up the second, down the third, and so on. The bottom transitions
are horizontal. The sole possible change in the bottom profile
comes after an even number of columns, where the traversal
connects at the top. The top transitions are horizontal as well.
All changes of the top profile come just before or after a child
range or at the start of its extra suffix. Each comes after an
odd number of parent columns, by the starting parity and the
even widths and remainders, so the traversal connects at the
bottom there. It therefore runs from the top of the first column
to the top of the last. These columns have no child above them.

Connect those two ends vertically to the two prescribed arms.
Subtracting the child areas leaves \(L\) less the two arm sizes,
so their inclusion gives exactly \(L\) interior sites on this path.

\subsubsection{The remaining hexagon}

The unassigned interior still consists of nonempty columns
\(x=1,\ldots,2n-1\). Before deletions their first and last
coordinates were \(\max(1,x-n+1)\) and \(\min(2n-1,x+n-1)\).
All deletions start at the top of the column. The adjustment
rectangle, all maximal ranges and their extra suffixes start
at an even column and end at an odd one when nonempty.
Consequently changes caused by deletions occur only after odd
columns. Traverse down column 1, up column 2 and so on through
column \(2n-1\). All altered transitions are at the untouched
bottom. Every actual connecting step is horizontal or \((1,1)\)
since each original profile increases by zero or one. The first
site is \((1,1)\), the last \((2n-1,2n-1)\). Both have the
claimed boundary neighbors.
\end{proof}

\FloatBarrier
\Needspace{8\baselineskip}
\subsection{Exterior paths of prescribed lengths}\label{outside}
Use the parameters of the reduction (\S\ref{tri}) and the assignment
of visits (\S\ref{sweep}). In the following, height \(t\) means
\(y=-1-t\), with \(t=0\) the white line just above the top side.
Moving vertically, horizontally or diagonally by \((1,1)\) in
the original coordinates is allowed.

Suppose the item order is arranged in triples of sum \(B\), one
triple per bin. The left and right end stations are included in
the first and last bins respectively. Insert one frame dimer
\(HH\) between successive bins. Write \(d_j\) for the first
coordinate of dimer \(j\), \(1\le j<m\). Put \(d_0=0\),
\(d_m=M+1\), the beginning of the long block at the right.
The bins occupy the rest of \(1,\ldots,M\). Their item widths
sum to \(UB\) per bin. The non-item widths in all bins and
all dimers together occupy
\[
        E=M-UmB=(b-s+1)r+2m\le 2(b+1)r.
\]

\subsubsection{Frame}

The \(m\) P runs of length \(F=UB+10(b+1)r\) have endpoints
on the white line at
\[
 \alpha_1=-1,\qquad \alpha_j=d_{j-1}\ (j>1),\qquad
 \beta_j=d_j-1\ (j<m),\qquad \beta_m=M+1.
\]
These are precisely the private white at the left corner, the
two assigned whites of each dimer, and the white between the
first two H's of the long right block. The horizontal spans
\([\alpha_j,\beta_j]\) are disjoint. The two P sites of every
visit in bin \(j\) are strictly between its endpoints.

For horizontal displacement \(\Delta\), a route up \(t\) steps,
across \(\Delta\) steps and down \(t\) steps has
\(2t+\Delta+1\) sites including the endpoints. Take
\(t=\lfloor(F-\Delta-1)/2\rfloor\). If one extra site is needed,
replace the first horizontal step by a step up and a diagonal
down and right. Since \(\Delta\le UB+E+2\), the horizontal
portion is above height \(2(b+1)r\). These frame paths are
disjoint. Their vertical arms have horizontal coordinates
outside the visit routes.

\subsubsection{Visits}

The first visit joins \(W_0\) directly to \(W_1\). Every other
visit requires \(Q=4M\) sites, including its white ends. Its
span has width \(r\le\Delta\le M\). These intervals are disjoint
or strictly nested, and none contains an endpoint of the first
visit. Put
\[
   J=\left\lceil 8M/r\right\rceil+4.
\]
Give a visit rank one plus the number of strictly contained
visit intervals. Use height \(t=2J\) times its rank for the
base horizontal part. The estimates
\[
 M\le 2UmB,\quad J\le 16zmB+5,\quad 2(b+2)J<r
\]
follow from \(r=z^2,\ U=z^3,\ z=1024(b+1)(mB+1)\).
The rank is at most \(v=b/2+1\). Thus the entire route, including
the detours below, stays below height \(r\). In particular the
base site count \(2t+\Delta+1\) is below \(Q\).

For an odd required increment use the one-site replacement on
the first horizontal step as in the frame construction. Use
\(r/4\) disjoint horizontal edges starting at offsets
\(2,4,\ldots,r/2\) from the left endpoint for even increments.
An edge can be replaced by going up \(u\), across one and down
\(u\), adding \(2u\) sites for any \(0\le u\le J\). The total
capacity \(rJ/2\) exceeds \(Q\). All these added sites have
different horizontal columns on distinct detours, strictly
inside the span, with the possible first-step extra site on
the left edge above the ascent. Therefore the route is simple.

When one interval contains another, the outer vertical arms are
outside the inner span and its horizontal portion is above the
entire inner route by the rank separation. Disjoint spans give
disjoint routes. The frame is higher still. Every new site is at
height at least one, outside both the hexagon and the white
cycle. This proves simultaneous realization of all prescribed
P lengths.

Together these constructions supply all paths invoked in
\secref{tri}. In particular, none of the choices made after the
partition is known changes the input word or the threshold.
Proposition~\ref{prop:partition} and the NP verifier in \secref{intro}
therefore establish the triangular case of Theorem~\ref{thm:main}.

\FloatBarrier
\Needspace{8\baselineskip}
\section{Encoding a coloring at the six tips of an octahedron}\label{fcc}
We use the six signed axes of an octahedron as colors.
A graph edge receives a distinct size. At each tip the surface
admits precisely four paths of that size. Each endpoint of the edge
will require all four paths at its chosen tip. This exclusion is
useful only if the different demands of a vertex stay together.
We enforce this by a second choice of connector length.
Figure~\ref{fig:fan} shows the four paths for one size.

\diagram{fan}{Projection along a tip axis. Four size-three paths surround the same tip. Panel B follows the top-right path from its private leaf. The induction forces one ray attachment per sector.}

\subsection{Reduction}

Use proper six-colorability of a finite simple graph \(G\) with at
least one edge.
It is NP-hard by the classical hardness of three-colorability
\cite{gjs}.
Adjoin a triangle to a three-colorability input and connect its
three vertices to every old vertex. Exactly three colors are used
on the triangle and those colors are forbidden on the old vertices.
The converse extension is immediate. Isolated vertices, if any,
can be ignored.

Number the \(e\ge1\) edges of \(G\) by distinct sizes \(2,\ldots,d\),
where \(d=e+1\). Use the following integer parameters.
\[
\begin{aligned}
 H_0&=1024+32d, & L_s&=64H_0, & K&=10H_0,\\
 p&=4(d+2)^2, & m&=\max(p+6,L_s+2d+10), & n&=2m,\\
 N&=n+2K. &&
\end{aligned}
\]
\[
               L_b=2K+40\big(N/2+4+5(16N-1)\big).
\]

The map from the graph to the word has two steps. First prepare an ordered list of \(16n\) positive sizes \(k_i\),
of sum \(4n^2+2\), with a choice of join between each successive pair.
A size counts black sites on an alternating path between radii
\(n\) and \(n+2\) in the \(\ell_1\) norm. The black sites have
radius \(n\). A white site has radius \(n+2\). Each internal single P
connects two black sites through a white site. In a longer P gap the
first and last P are distinct white ends, and the entire gap is
called a join. Thus its length includes these two ends.

\begin{enumerate}
\item Filling the surface (\S\ref{fill}) gives a fixed list of paths from
   \(m,d\) alone. Reserve its two distinguished paths for the first
   and last positions. Their respective endpoint colors are black
   to white and white to black. Every other path has white ends.
   The construction gives 30 paths of size one and exactly 24 of
   each size \(2,\ldots,d\). All other sizes exceed \(d\).
\item Immediately after the first position, append a group for each
   nonisolated vertex in vertex order. For each incident edge in
   number order, put \textbf{four copies} of its size into that group.
   These entries consume eight of the 24 copies of each edge size.
   Put a short join between every two consecutive entries of the
   same vertex group, including between consecutive sets of four.
\item Append the 30 ones and sixteen remaining copies per edge size.
   Then append all unused ordinary paths of larger sizes, first
   the remaining fan rows in increasing size order and then the
   remaining central paths in increasing size order. End with the
   reserved last path. All joins other than those specified in step 2
   are long. This entire list uses no coloring information.
\end{enumerate}

Next convert the list into a single chain. For even \(s\) write \(v(s)=1+\sum_{j=2,4,\ldots,s}(4j^2+2)\).
Set \(B_i=A(k_i)=H(PH)^{k_i-1}\). With \(L_i=L_s\) for a short join
and \(L_i=L_b\) otherwise, output
\[
 \begin{aligned}
 S&=H^{v(n-2)}B_1P^{L_1}B_2\cdots P^{L_{16n-1}}B_{16n},\\
 T&=5v(n)+1+(4n^2+1)-6(n+1)^2 .
 \end{aligned}
\]
The function \(v(s)\) counts sites in the filled octahedron of
even radius \(s\). Indeed, at each radius \(j>0\) there are
\(6+12(j-1)+4(j-1)(j-2)=4j^2+2\) sites, according as one, two
or three coordinates are nonzero.
Here \(n=O((e+1)^2)\), \(L_s,L_b=O(n)\). Listing the surface
requires \(O(n^2)\) sites and the explicit output has \(O(n^3)\)
letters, hence polynomial size and construction time. Powers merely
describe repetitions in an ordinary binary-alphabet input.

\begin{proposition}[FCC reduction]\label{prop:color}
The maximum score of \(S\) is at most \(T\), with equality if and
only if \(G\) has a proper six-coloring. The word \(S\) satisfies
the restriction in Theorem~\ref{thm:main}.
\end{proposition}

\subsubsection{Example of the encoding}

For a triangle on \(a,b,c\) number \(ab,ac,bc\) by \(2,3,4\).
The three vertex groups in the size list are
\[
   \underbrace{2\,2\,2\,2\,3\,3\,3\,3}_{a}
   \quad\big|\quad
   \underbrace{2\,2\,2\,2\,4\,4\,4\,4}_{b}
   \quad\big|\quad
   \underbrace{3\,3\,3\,3\,4\,4\,4\,4}_{c}.
\]
Each digit \(t\) stands for \(H(PH)^{t-1}\). There are seven
short joins within each group. Each bar is a long join. For
instance, \(a\) exhausts size 2 and size 3 at its tip, excluding
\(b\) there by size 2 and \(c\) there by size 3.

\subsection{A fold meeting the threshold gives a coloring}

Mark both backbone edges bounding each positive internal P gap.
Let \(h\) count H's, \(g\) positive gaps, \(\ell\) gaps longer than
one, and \(r\) consecutive groups of positive gaps in the list of
gaps between successive H's. Here
\[
 (h,g,\ell,r)=(v(n),4n^2+1,16n-1,1).
\]
For the set of H sites let \(\delta\) count edges to its complement
and let \(a\) count sites incident to marks, of either color.
Theorem~\ref{thm:rigidity} gives \(D=2\delta-3a\ge18\).
For score \(s\) the counting identity in \secref{rigid} gives
\[
  4s=20h+4-2g-3(\ell+r)-D=4T+18-D .
\]
Thus \(s\ge T\) forces equality. The H set is a filled regular
octahedron. Surface extraction (\S\ref{shell}) shows that its
radius is \(n\), that its center can be translated to zero, and
that retaining just the marked edges gives the specified alternating
paths with the specified endpoint colors. The extraction uses only
\(L_i\ge2\). In particular, the first and last paths are distinguished
by their black ends even though no vertices are pinned in the input.

By Lemma~\ref{lem:rows}, for each edge size \(t\)
there are exactly four paths of that size at each tip. Both white
ends of each such path have signed axial coordinate \(n+1-t\)
and transverse absolute sum \(t+1\). Ends belonging to different
tips differ by at least \(n-2d\) in one coordinate. A short join
has only \(L_s-1<n-2d\) steps between its white ends. Therefore
all the paths in one vertex group belong to a single tip. Give
the vertex that color. If two endpoints of an edge had the same
color, eight distinct paths of its size would be needed at one
tip, contradicting the four available. This proves soundness for
\textbf{every} fold meeting the threshold.

\subsection{A coloring gives a fold meeting the threshold}

Identify the six colors with the signed axes. Use the fixed
surface of \secref{fill}. For each incident edge at each vertex,
use the four rows of its size at that vertex's tip. Proper coloring
makes these assignments disjoint. Each size now has four unused
tips giving its sixteen filler rows. Assign all remaining sizes
according to the fixed list. Use the same cyclic orientation throughout.

The black start of the first path has a neighbor at radius \(n-2\).
Cut the interior Hamiltonian cycle (\S\ref{shell}) to traverse
the whole inside once and end at this neighbor. Step to the black
start. Every short join now connects two distinct white ends at
the same tip in levels \(2,\ldots,d\). Every white end belongs to
exactly one join. Lemma~\ref{lem:routes} realizes all
these joins simultaneously with precisely their prescribed lengths
including the two white ends of each. The paths and joins therefore
spell exactly \(S\) in one self-avoiding walk.

For completeness the radius-\(n\) shell has six tips, \(12(n-1)\)
open edge sites and \(4(n-1)(n-2)\) open facet sites, by counting
positive integer compositions. Their numbers of outward neighbors
are respectively 8, 5 and 3. The inner sites have no outward edges.
Thus \(\delta=12(n+1)^2\). The H's have \(6h-\delta/2\) geometric
adjacencies, of which \(h-1-g\) are covalent, giving exactly \(T\)
contacts. In the word \(S\), the first H of \(B_1\) extends the initial run.
All remaining H's follow positive P gaps of lengths \(1,L_s,L_b\).
This proves Proposition~\ref{prop:color} subject to the boundary
inequality, surface construction and routing arguments that follow.

\FloatBarrier
\Needspace{8\baselineskip}
\section{A sharp marked boundary bound on FCC}\label{rigid}
\begin{theorem}[Marked boundary inequality]\label{thm:rigidity} Work in the even-sum sublattice of \(\mathbb Z^3\)
with step set \(V\) the twelve signed permutations of \((1,1,0)\).
Color a finite set \(X\) with at least two sites black and its complement white.
Select a set of black--white edges, called marks, with at most two
marks incident to any one site of either color. Write
\(\delta\) for the number of black-white edges and \(m\) for the
number of sites of either color incident to at least one mark. This local \(m\)
is the count denoted by \(a\) in \secref{fcc}.

Then \(D=2\delta-3m\ge18\). If \(D=18\), then for an integer center \(c\) and an
integer \(n\ge1\),
\[
                X=\{x\text{ in FCC}:\|x-c\|_1\le n\},
       \qquad n\equiv c_1+c_2+c_3\pmod 2.
\]
Call a white site private if it has exactly one black neighbor.
All boundary black sites are marked. All adjacent white sites are
marked except for exactly two private neighbors at each of the six
tips. Each tip marks two other private neighbors. Each black site on
an open octahedron edge marks its unique outward neighbor on the
corresponding white edge.

\end{theorem}
We first relate this inequality to the HP score. For a linear HP
string write \(h\) for the H count, \(g\) for the
number of positive P gaps between successive H's, \(\ell\) for the
number with at least two P's, and \(r\) for the number of consecutive
groups of positive gaps. Mark the two backbone edges bounding each
positive internal gap, ignoring any initial or terminal P run.
For \(S\) this marks all edges between letters of different types.
The numbers of marked black and white sites
are \(g+r\) and \(g+\ell\), respectively. The contact score \(s\)
counts geometric H pairs less \(h-1-g\), so
\[
           4s=20h+4-2g-3(\ell+r)-D .
\]
Here \(h\ge1\). For a one-H chain there are no marks and \(D=24\). The size
hypothesis matters for arbitrary markings. A singleton with two
marks has \(\delta=12,\ m=3,\ D=15\), and one mark gives \(D=18\).
For \(h\ge2\) the bound below applies directly.
Thus attaining the unrounded upper bound forces the shape in this
theorem. The converse in \secref{fcc} must realize the prescribed input
string on this shape.

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
We express \(D\) as a sum of nonnegative local losses and show
that each of the six extreme coordinate planes accounts for at
least three units. At equality each plane contains just one black
site. We then exclude a local configuration with two sites of each
color. This last step controls the convex hull and rules out holes
in the octahedron.

\subsection{Local accounting and finite facts}

Use brackets for indicators. At each site let \(O\subseteq V\) point to its opposite-color neighbors
and \(M\subseteq O\) to its marked neighbors. Let \(B(p)\) consist of
\(p\) and its four neighbors in \(V\). Write \(d\) for the local
loss defined below. This notation is local to the rigidity proof and
is independent of the largest edge size in \secref{fcc}. Then
\[
      d=|O|+3[|M|=2]-\sum_{p\in M}|B(p)\cap O|\ge0,
      \qquad \sum d=D.
\]
Indeed the closed neighborhoods of two different directions overlap
in at most three places. Each marked edge contributes six to the
subtracted sum, counting the two ends and its four common neighbors.
In more detail, each common neighbor has color opposite to exactly
one endpoint. If there are \(a_1,a_2\) sites of marked degree one
and two, then twice the number of marks is \(a_1+2a_2\).
Summing gives \(2\delta+3a_2-3(a_1+2a_2)=D\).

For each of the six signed coordinate directions take the outermost
occupied plane, called a supporting plane. Count the two opposite
directions separately even if their planes coincide. Call a black
site \emph{shared} if it belongs to two or more of these planes.
The black sites \(A\) in a given plane form a finite subset of a square
grid. For example, on an \(x\)-plane the grid basis is
\((0,1,1),(0,1,-1)\). Each white neighbor one level above corresponds to a unit square
with \(j\ge1\) black corners in that plane. At this white site let
\(a\) be the number of marks and \(b'\) the number of marked corners
having both neighboring corners black. Assign the square surplus
\[
                    e=d+a-j/2+b'/2-[j=1]/2.
\]
A black site on \(q\ge1\) of the six planes has \(p\) perpendicular
pairs among them. Let \(u\) count its marks going outward in at least
one of these directions and let \(b\) count its contributions to
the \(b'\)'s. Assign the black surplus
\[
                      S=d+2q-p-u-b/2 .
\]
The exact decomposition is
\[
 D=\sum_{\text{planes}}\left(\tfrac12 n_1+\sum e\right)
                  +\sum_{\text{support black}} S+\sum_{\rm rest}d,       \tag{1}\label{eq:balance}
\]
where \(n_i\) counts squares with \(i\) black corners and the last
sum omits the black sites on supporting planes and the white
sites represented by squares on those planes.
This follows by summing \(j\) over the squares to obtain \(4|A|\).
A white site shared by two planes lies above a unique black corner.
Its duplicated loss is one minus the indicator of that shared mark,
exactly accounted for by \(p\) and counting \(u\) without duplication.
Indeed, a site beyond two planes can reach a black site only by
decreasing both excess coordinates by one. It cannot be beyond
three planes. Thus there is one such repeated white for each
perpendicular pair at a black site. Its two copies contribute one
extra unit in total to the sum of losses plus marks, canceled by
the corresponding term of \(-p\). The \(b'/2\) terms cancel
against the black \(-b/2\) terms.
There are at least four singleton squares on each plane. For each
of the four signed transverse axes, take an extreme site and the
square extending from it in that direction. For instance on an
\(x\)-plane the square extending in \(+y\) has two other corners
one unit higher in \(y\) and the last two units higher. The
four squares are distinct even if the extreme sites coincide.

We need the following local facts. We prove them below by hand.
A planar neighbor is one step away in the square grid.
A balanced tetrahedron consists of four mutually neighboring sites
with two of each color.

\begin{itemize}
\item \(e\ge0\). For \(j\ge2\), \(d\le2e\). In this range \(e=0\)
  requires a single mark at a corner adjacent to all other black
  corners. For \(j=4,\ e=1/2\) there is one mark and \(b'=1\).
\item If \(q\ge2\), then \(S\ge q\). Here \(q=6\) is excluded.
  When \(S=q\) and no two planes are opposite, \(b=0\). For
  \(q=2\) there are two perpendicular black planar neighbors
  in at least one of those planes. For \(q=3\) there is precisely
  one black planar neighbor in each.
\item For \(q=1\) write \(k\) for the number of black planar neighbors.
  Write \(w\) for the number of \textbf{unmarked} upward edges at this
  site whose two adjacent planar corners are both white. This
  includes every unmarked singleton square at the site.
  We have \(S\ge0\). If \(S=0\), two marks go upward and either
  \(b=2,\ k=4\), or \(b=d=w=0\) and when \(k=2\) the neighbors
  are perpendicular. If \(0<S\le1,\ k>0\), then \(d+w\le 2S\).
  If \(k=0,\ S\le1\), then \(S=d=1\), there are two upward marks,
  and the four downward neighbors are exactly the black neighbors.
  No balanced tetrahedron meets this last site.
\item At either color, if \(d=0\) and there is no incident balanced
  tetrahedron, then \(|O|\le5\) and \(O\) does not contain all four
  directions going up in any signed coordinate.
\end{itemize}

\subsubsection{Proof of the local facts}

\textbf{Cube description.} Identify the directions with the midpoints
of the twelve edges of the cube with vertices \((\pm1,\pm1,\pm1)\).
Two directions are FCC neighbors precisely when the cube edges
meet (Figure~\ref{fig:cube}). Thus \(B(p)\) consists of the five edges incident with the
two endpoints of edge \(p\). Adjacent edges have exactly three
edges common to their closed neighborhoods, namely the star at
their shared vertex. Disjoint edges have at most two, since only
edges joining the two endpoint sets qualify and the cube is
triangle-free. If \(d=0\), all of \(O\) is covered and in case
of two marks they meet and their common star belongs to \(O\).
The eight stars correspond to the eight tetrahedra through the
site. A balanced tetrahedron means exactly two edges of a star
lie in \(O\). A signed upward set is a square face of the cube.
Its four planar directions are the edges parallel to its normal.

\diagram{cube}{The direction graph at an FCC site is the line graph of the cube. Dots indicate the edge midpoints corresponding to the highlighted directions.}

\textbf{Exterior square.} At the white site \(O\) is a subset of a
four-cycle. For a singleton \(e=0\), with loss one if unmarked
and zero otherwise. For \(j\ge2\), no marks give \(d=j,\ e=j/2\).
With two marks their overlap within the cycle has size at most
two, so \(d\ge1\) and \(e\ge d\). With one mark and \(z\) adjacent
black corners, \(d=j-1-z\) and \(2e-d=1-z+[z=2]\ge0\).
This proves the exterior claims, including the equality cases.

\textbf{Multiple planes.} There are \(4q-p\) forced edges of \(O\)
in the union of the corresponding cube faces. Always
\(d\ge |O|-7\), and if \(b>0\) one mark covers at most three
edges of \(O\), giving \(d\ge|O|-5\). A mark crossing two
supports gives only singleton squares there, so \(b\le u\le2\).
Consequently \(S\ge6q-2p-9\) if \(b=0\), and
\(S\ge6q-2p-8\) otherwise. The largest \(p\) for
\(q=2,3,4,5\) are respectively \(1,3,5,8\), by distributing
the faces over three axes. This suffices except for two
perpendicular faces. For three nonopposing faces equality needs
\(b=0\) and exactly the nine forced edges in \(O\), leaving one
black planar neighbor per face.

For two perpendicular faces and \(b>0\), equality \(S=2\)
would require \(b=2\) and \(d=|O|-5\). Both marks would cover
at most three edges each, giving \(d\ge |O|-3\), impossible.
For \(b=0\) we need \(d\ge1\). This holds if \(|O|\ge8\).
When \(O\) is exactly the union of the two faces, only their
common edge has all five covered edges inside the union. Thus
two marks cannot both cover five, proving the bound. Equality
\(S=2\) then requires \(|O|\le8\). In the forced union each
face has two remaining planar directions, perpendicular to one
another. For example for \(+x,+y\), on the first plane they
are \((0,-1,\pm1)\), and on the second \((-1,0,\pm1)\).
One extra edge of \(O\) cannot remove a direction from both pairs.

\textbf{One plane.} Work with the upper cube face, its four vertical
edges and the lower face. With \(u=0\) we have \(S\ge2\).
With \(u=1\) the edge opposite the upper mark on that face is
uncovered unless a second mark covers it. For zero loss a second
mark must meet the first. The only such marks off the upper face
are vertical at its endpoints and cannot cover the opposite edge.
Thus \(d\ge1\) and \(S\ge3/2\). It remains to treat \(u=2\).

Label a vertex of the upper square by 1 if the corresponding
vertical edge is outside \(O\), and 0 otherwise. The sum of the
labels is \(k\). Let \(l\) count lower edges in \(O\). Then
\(|O|=8-k+l\). Each upper mark covers five minus the sum of
its two labels. Thus, writing \(A\) for the sum of the labels
on the two marked edges with multiplicity, we have
\[
         d=1-k+l+A,\quad S=d-b/2.
\]
Here \(b\) counts marked edges labeled 11 and \(w\) unmarked
edges labeled 00. For \(k=0\), \(S=d=1+l\). If this is at most
one, only the four lower edges are outside \(O\), and every
star has one or three edges in \(O\), as claimed.

Suppose \(k>0\). To show \(d+w\le2S\) it suffices to check
\(b+w\le d\) when \(S>0\).

\begin{itemize}
\item For opposite marks \(A=k\), so \(d=1+l\). If \(b=0\),
  \(w\le1\), since the two unmarked edges together see every
  vertex. If \(b>0\), \(w=0\), since each unmarked edge touches
  a marked 11 edge. Thus \(b+w\le d\) except when \(b=2,l=0\),
  giving \(k=4,S=0\).
\item For adjacent marks write \(a,c\) for the labels at the shared
  vertex and the opposite vertex, and \(f\) for the sum of the
  other two. Then \(d=1+l+a-c,\ b=af,\ w=(1-c)(2-f)\).
  If \(a=0,c=1\) then \(b=w=0\). In this case \(k=2\) gives
  adjacent 1 labels, hence perpendicular planar neighbors.
  If \(a=c=0\) then \(f\ge1\), so \(b+w\le1\le d\).
  If \(a=1,c=0\) then \(b+w=2\le d\).
  If \(a=c=1\) then \(b+w=f\le1+l=d\) except when
  \(f=2,l=0\), again giving \(k=4,S=0,b=2\).
\end{itemize}

In every ordinary case \(b+w\le d\) implies \(S\ge d/2\).
The only zero-loss possibility there was \(a=0,c=1,l=0\).
This proves the single-plane assertions.

\textbf{Zero loss without a balanced tetrahedron.} With at most one
mark, \(O\) lies in a single closed neighborhood. It contains
at most five edges and cannot contain a whole square face. With
two marks, the common star belongs to \(O\). At the far end
of each marked edge, the other two edges of its star must both
belong to \(O\) or both be absent, to avoid a balanced tetrahedron.
These are the only further edges covered. Both pairs cannot be
present. At the corner opposite the common vertex on the face
containing the marks this would put two edges in \(O\), with
the third uncovered. Hence \(O\) is a star or two stars sharing
an edge. Neither contains a whole face, and the size is at most
five. This completes the local proof.

\subsection{The lower bound and exclusion of shared sites at equality}

Allocate one unit of \(S\) per incident plane at a shared site.
Each plane with any such site then gets at least three units
including \(n_1/2\). A plane with none gets the sum of the actual
black and exterior losses there. This integer is at least two.
If it were two, all surpluses there would vanish. We show this
is impossible.
No square could have four black corners. A three-corner square
would need a mark at its central corner, giving \(b>0\) there.
Then \(S=0\) would force four black planar neighbors. All four
incident squares would need marks from this same corner, impossible.
Consequently each contributing square is a singleton or an adjacent
pair. All singletons have marks by \(w=0\), and each pair has one
mark. Counting marks and then corners gives
\(n_1+n_2=2|A|\) and \(n_1+2n_2=4|A|\), impossible since \(n_1>0\).
This proves that every plane gets at least three and hence \(D\ge18\).

From now on assume \(D=18\). Equality in~\eqref{eq:balance} forces exactly three per plane and zero loss
in the last sum. Every plane meeting a shared site meets just one,
has \(n_1=4\), and has all its \(e\)'s zero. Nonshared black sites
on it have \(S=0\), and shared sites have \(S=q\).
No two opposite planes can coincide. Otherwise every black site
would belong to both, against uniqueness of the shared site.

On a plane with a shared site there is no square with four black
corners. A square with three would have a mark at its central
corner, the one adjacent to both others. Such a corner contributes
to \(b\), so it would be nonshared with \(S=0,\ k=4\). All four
of its incident squares would then have three black corners, each
requiring a mark at that same corner. Four marks are impossible.
Thus perpendicular planar neighbors at a black site are impossible,
ruling out \(q=2\).

For \(q=3\) each of the three planes has just one black planar
neighbor of the shared site. A nonshared site on such a plane
cannot have two opposite black planar neighbors by the \(S=0\)
test and absence of perpendicular pairs. Thus that neighbor is
the other endpoint of a domino. A square with two diagonally
opposite black corners alone would have positive \(e\). The
neighbor therefore sees two singleton squares on the side away
from the shared site, and must mark both since \(w=0\). Both
two-corner squares of this domino must consequently be marked
from the shared site. Repeating in all three planes requires six
upward incidences there. Two marked edges contribute at most four.
This rules out \(q=3\) as well.

\subsection{Each supporting plane is a singleton}

Fix one plane. There are no shared sites, and
\[
             \sum S+\sum e=3-n_1/2\le1.
\]
The actual sum of \(d\) over the plane's black sites and the white
sites one level above is three.

First suppose a black site has \(k=0\). It spends the entire
surplus, so \(n_1=4\) and all \(e\)'s vanish. Diagonal pairs without
a third black corner are forbidden. The isolated site therefore
accounts for four singleton squares by itself. Any remaining
sites would account for at least four more. This proves the claim
in this case.

Assume now \(k>0\) everywhere. Call a site with \(S=0,b=2\) a
center. In the absence of centers, the black losses and all losses
on singleton squares together are at most \(2\sum S\), by the
\(d+w\) bound and the \(S=0\) test. The remaining exterior losses
are at most \(2\sum e\). This would make the actual sum at most two.

At a center all four planar neighbors are black. Each of its
four incident squares therefore has at least three black corners.
The two squares that do not receive a mark from the center must
each spend at least half a unit of \(e\). All black surpluses are
then zero, \(n_1=4\), and exactly these two squares have \(e=1/2\).
\textbf{Every center must leave these same two squares unmarked by it.}
Neither can have four black corners, since it would have a mark
contributing to \(b\), necessarily from a center. The other two
squares have zero surplus and also cannot have four black corners.

All four diagonal neighbors of the center in the plane are thus
white. Each of its four black neighbors has the center as a
neighbor, and at most one further neighbor in the opposite
direction. It cannot have this second neighbor by the \(S=0\)
test. No square can consist of a diagonal pair of black corners
since that costs \(e\ge1\). Each of these four arms consequently
has two singleton squares on its outer side. This contradicts
\(n_1=4\), completing the proof.

\subsection{The six tips determine the entire body}

Each tip now has exactly the four black neighbors one step down,
two marks going up, and \(d=1\). Precisely two white sites above
it have \(d=1\) and each has just that tip as black neighbor.
These are all sites of positive loss. None is incident to a
balanced tetrahedron. We claim that no balanced tetrahedron occurs anywhere.

For clarity, the implication used here has a short direct proof.
At one endpoint of a lattice edge, its direction corresponds to a
cube edge. At each end of that cube edge the two other incident
cube edges are adjacent, and the two pairs have no cross adjacency.
Thus the four common lattice neighbors induce two disjoint edges,
giving exactly two tetrahedra. Every lattice triangle belongs to
just one tetrahedron.
If a balanced tetrahedron exists, its four sites are all good
(\(d=0\)). At a good site every opposite neighbor must be covered
by a marked direction's closed neighborhood. Two marks must
overlap on three opposite neighbors. Thus if there are two marks,
they lie in one tetrahedron whose other three sites are all of
the opposite color. In particular two marks inside a balanced
tetrahedron cannot share an endpoint.

Nor can the tetrahedron have two disjoint marks. Consider one
of its other mixed edges \(xy\), with \(x\) black and \(y\) white.
The other tetrahedron through this edge has two further vertices
\(a,b\). Neither is adjacent to the internal mate of either endpoint,
since the common neighbors of \(x,y\) induce two disjoint edges.
Both \(a,b\) require coverage at the endpoint of color opposite
to them. A second mark at an endpoint cannot go to either of them,
by the overlap condition with its first mark. It cannot cover both
by a third direction either, since the triangle with that endpoint
and \(a,b\) has unique completion at the other endpoint. Hence
both \(x,y\) need second marks. Applying this also at the other
unmarked mixed edge forces second marks at all four vertices.
At either endpoint of an original marked edge the second mark
must complete a monochromatic triple of opposite neighbors with
the first mark. This cannot happen in the given balanced tetrahedron,
so it must happen in the other tetrahedron on the marked edge.
The endpoints have opposite colors, requiring both further vertices
to have both colors at once.

Thus there is at most one internal mark. Take a mixed edge whose
two endpoints are free of internal marks. Both must cover this
edge by marking toward the two further vertices of the other
tetrahedron on the edge, one to each because of the colors.
That tetrahedron is balanced with disjoint marks. This gives
the required contradiction.

Every vertex of the convex hull of \(X\) has at least six white
neighbors. Indeed a strictly exposing linear functional can be
perturbed to be nonzero on all steps, and six steps increase it.
The last local fact above therefore leaves only the six
tips as possible vertices. Each tip is itself uniquely exposed.

For a signed axis \(e\), denote its tip by \(v_e\). A functional
\(u\) maximized there must satisfy
\[
                 u\cdot e\ge |u\cdot e'|
       \qquad(e'\text{ perpendicular coordinate axis}),
\]
by the four downward neighbors. The six cones so defined have
disjoint interiors and cover space. Since some tip always maximizes
the functional, all of the interior of each cone selects its own
tip. Continuity gives the same weak maximum throughout the closed
cone. At a wall shared by perpendicular \(e,f\), the two tips tie
on a relatively open set of the plane orthogonal to \(e-f\). Hence
\(v_e-v_f=n_{ef}(e-f)\) with \(n_{ef}>0\). Around any triple of
mutually perpendicular axes these three coefficients agree by
adding the differences. The eight sign triples are connected by
one-sign changes, each preserving a pair. All the coefficients
therefore equal one \(n\), and \(v_e=c+ne\) for a common \(c\).
The tips have integer coordinates and lie in FCC, giving the
claimed integrality and parity. The hull is the stated octahedron.

We first rule out boundary holes. On any triangular facet
with signs \(\sigma_i\), each lattice point has nonnegative
integer coordinates \(t_i=\sigma_i(x_i-c_i)\) summing to \(n\).
All sites on the lines between tips are black. To see this, start
at either tip and follow the segment toward a perpendicular tip.
At an open segment site there are five neighbors strictly outside
the hull (increment both nonzero magnitudes, or increment one and
move the zero coordinate either way). Any such black site is
already at the five-white-neighbor limit, so the next site along
the segment must be black. The first step exists by the four
downward neighbors at the tip.

If a facet interior has missing sites, take one with minimum
\(t_1\). Its two neighbors obtained by transferring a unit from
\(t_1\) to \(t_2\) or \(t_3\) are black. These two neighbors and
the missing point form a triangle. Its unique tetrahedral
completion is the site with coordinates \((t_1,t_2+1,t_3+1)\),
outside the hull. This gives a balanced tetrahedron, impossible.

Among any remaining missing FCC points of the hull choose one of
greatest first coordinate. It has radius at most \(n-2\) by parity.
Its four upward neighbors are all
in the hull and therefore black. This white site has zero loss
and no incident balanced tetrahedron, contrary to the last local
fact. Thus the hull is filled.

Every black or white site on a mixed edge must be marked when
its loss vanishes. Only the two unmarked exterior singleton sites
per tip are exceptions. A white site one step out from an open
black edge site along the two nonzero coordinates has only that
black neighbor, forcing the mark.
\end{proof}

\FloatBarrier
\Needspace{9\baselineskip}
\section{Alternating paths on the octahedral surface}\label{surface}

\FloatBarrier
\Needspace{8\baselineskip}
\subsection{Extracting the paths and traversing the interior}\label{shell}
Return to the parameters of \secref{fcc}. The black shell has
radius \(n\) and the white shell radius \(n+2\), in the \(\ell_1\)
norm. We show first how the threshold fixes the alternating paths.
In the reverse direction we must put all \(v(n-2)\) initial H's
inside the black shell and enter the first path at its prescribed end.

A fold with at least \(T\) contacts has \(D=18\), hence a filled
octahedron of H's. The radius must be \(n\). Indeed the two possible
center parities give radii \(s\) with counts
\(\sum_{j=s,s-2,\ldots>0}(4j^2+2)+[s\text{ even}]\), strictly
increasing in \(s\). In fact subtracting the count at \(s-1\) from
that at \(s\) gives \(2s^2+2s+1\) by induction. Thus the center has
even sum, and translating it to zero preserves FCC.

All mixed edges run between the two shells. The marked H's of the
chain are exactly the H's in the \(B_i\)'s, numbering \(4n^2+2\),
so they occupy the entire black shell. Retain only the HP edges
of the walk. Each internal single P gives two consecutive such
edges, and each long P run contributes one edge at each end.
Discard isolated sites. The resulting paths have exactly the sizes
and endpoint roles required in \secref{fcc}. This argument is independent of the
route taken by the long connectors.

\subsubsection{Entering the surface from the interior}

Suppose the paths have been placed. Their white vertex count is
\(\sum_i(k_i+1)-2=4n^2+16n\). This is the largest possible.
Of the \(4(n+2)^2+2\) white vertices, six axis vertices have no
black neighbor. Each of the six black axis tips has four private
white neighbors, only two of which can be used. These exclusions
already account for all 18 unused whites. In particular, the black
start of the first path cannot be a tip since it has degree one.
Decreasing two nonzero magnitudes by one gives it a neighbor in
the inner filled octahedron of radius \(n-2\).

\begin{lemma}[Interior cycle]\label{lem:cycle}
For even \(n\ge4\), the graph induced by the FCC sites of radius
at most \(n-2\) has a Hamiltonian cycle.
\end{lemma}
\begin{proof}
Make one cycle per even radius \(s=2,4,\ldots,n-2\).
On shell \(s\), the section at level \(z\), for \(|z|<s\), is the
cycle \(|x|+|y|=a=s-|z|\) with steps changing both coordinates by one.
For a sign pair \(u,v\), denote the edge
\[
          (ua,0,z)\ \longleftrightarrow\ (u(a-1),v,z)
\]
by \(E(z,a,u,v)\). To merge levels \(z-1,z\), delete their
corresponding edges with \(u=-1,\ v=(-1)^{z+1}\), joining first
endpoints to one another and second endpoints likewise. As the
width changes by one, the new edges are FCC steps. The alternating
sign uses distinct edges in the same section. This operation
splices two disjoint cycles into one each time.

Insert each pole at \(z=\pm s\) into \(E(\pm(s-1),1,1,-1)\),
which has two neighbors of the pole as endpoints. At \(s=2\)
insert the origin into \(E(1,1,1,1)\) as well. To splice shell
\(s\ge4\) to the previous cycle, delete \(E(0,s-2,1,1)\) and its
translate by \((1,1,0)\) on shell \(s\), and join corresponding
endpoints. The translated edge starts at \((s-1,1,0)\), leaving
\(E(0,s,1,1)\) available for the next splice.
\end{proof}

Cut the cycle to end the traversal at the selected inner neighbor
of the first black start.

\FloatBarrier
\Needspace{8\baselineskip}
\subsection{Forced rows near the six tips}\label{rows}
Use the two shells (\S\ref{shell}) of radii \(n=2m\) and \(n+2\).
This lemma concerns the alternating paths recovered from any
successful linear fold. It is independent of the lengths of
connectors containing at least two P's.

\begin{lemma}[Forced rows]\label{lem:rows}
Let \(2\le d<m\). Suppose \(16n\) vertex-disjoint paths alternate
between the two shells and cover the black shell. Two distinguished
paths each have one end of each color and more than \(d\) black sites.
All other paths have two white ends. Suppose exactly 30 paths have
size one and exactly 24 have each size \(2,\ldots,d\), where size
counts black sites.

For each \(t=2,\ldots,d\) there are exactly four paths of size \(t\)
at each of the six tips. In coordinates with that signed axis first,
both white ends have axial coordinate \(n+1-t\) and transverse
absolute sum \(t+1\).
\end{lemma}
\begin{proof}
The hypotheses give \(4n^2+16n\) occupied white sites. As in
\secref{shell}, every white site with a black neighbor is used
except two private neighbors per tip. This forces the attachments
along the octahedron edges. We now propagate them across the facets.

\subsubsection{Geometry at a tip}

Use the positive \(x\) tip. Cyclically order the four transverse
signed axes \(+y,+z,-y,-z\). A sector is a consecutive pair in
this cyclic order. In one sector use nonnegative magnitudes as
the two transverse coordinates. We describe each site by these and
by its axial coordinate. No two tip regions meet through level
\(d\), since their dominant coordinate is greater than half the
corresponding shell radius.

At level \(t\) the black sites on the four rays are
\((n-t,t,0)\) in their respective sectors. Each has a mandatory
edge to the private white neighbor \((n+1-t,t+1,0)\).
This holds by rigidity (\S\ref{rigid}) or by the exact white count in
\secref{shell}. Hence it has at most one more mark.
The tip itself uses two private neighbors and is an entire path
of size one.

For level 1 the four sector whites \((n,1,1)\) must each be
covered. Each can be covered only by the tip or its two bordering
ray sites. The tip is full, and four ray sites have just four free
incidences in total. Therefore each sector white receives one
ray attachment. Its ray site forms an entire path of size one.
Over all tips this forces the 30 specified paths. Every ray
attachment goes to one of the two bordering sectors, and the
bijection has just two possible cyclic orientations.

\subsubsection{Induction}

Assume all smaller rows have been forced and used up their
multiplicities. In a sector and at level \(t\ge2\), consider
\[
  W_i=(n+1-t,i,t+1-i),\quad 1\le i\le t,\qquad
  X_i=(n-t,i,t-i),\quad 1\le i<t .
\]
After earlier rows have been removed the possible edges here
form the chain
\[
                W_1,X_1,W_2,\ldots,X_{t-1},W_t .
\]
Indeed a step out to white increases two magnitudes by one.
The only other possible black neighbor of an internal \(W_i\)
was in the previous row and has used both marks. Each end white
may also receive a mark from its bordering level-\(t\) ray site.
Each \(X_i\) can leave the displayed chain by at most one edge
to the deeper white \((n-t,i+1,t+1-i)\).

Suppose \(u>0\) of the displayed edges are omitted. The remaining
chain has \(u+1\) fragments. Every \(X_i\) using an edge to a
deeper white must omit a chain edge, and each omitted edge has
just one black end. Thus at most \(u\) fragments reach deeper.
A ray attachment always ends at a private leaf and cannot lead
elsewhere. At least one fragment, including any such attachments,
is an entire path.

No fragment can consist just of a white site. An isolated internal
white would be uncovered. An isolated end white must receive
a ray attachment, which would give another path of size one.
Consequently the closed fragment contains at most \(t-2\) of the
displayed black sites and at most one ray site, since it cannot
contain both end whites. Its size is smaller than \(t\). All
such paths have already been used. This contradiction forces
the entire displayed chain.

The intact chain needs at least one ray attachment to avoid
size \(t-1\). All four sectors at this tip together have just
four available ray attachments, so each receives exactly one.
The result is four complete paths of size \(t\), each with
two white ends. Repeating at all tips consumes exactly the
24 prescribed paths. This proves the induction.
\end{proof}

\FloatBarrier
\Needspace{8\baselineskip}
\subsection{Completing the surface with longer paths}\label{fill}
The input to this construction is \(d\ge2\), the largest encoded
size. Put \(p=4(d+2)^2,\ m\ge p+6,\ n=2m\). All coordinates here
are even-sum cubic. The goal is the path system of
\secref{shell}. We prescribe the 30 singletons
and 24 copies of each of \(2,\ldots,d\) required by \secref{rows}.
\textbf{All additional paths will have more than \(d\) black sites.}
Their sizes are determined by \(m,d\) alone.

\subsubsection{Six fans}

At every signed axis tip use coordinates \((x,y,z)\) with \(x\)
pointing out toward that tip and the other two axes the next two
coordinate axes in cyclic order. At a negative tip negate only the
axial coordinate. Use the cyclic order \(+y,+z,-y,-z\) for transverse
rays. At the tip take the black tip and the two private whites
\((n+1,1,0),(n+1,0,1)\).

In each sector write the two transverse coordinates as nonnegative
magnitudes along its consecutive rays, first ray first. At each
level \(t=1,\ldots,m-1\) start with the white leaf
\((n+1-t,t+1,0)\). For \(i=t,t-1,\ldots,1\) in turn append
\[
            (n-t,i,t-i),\qquad (n+1-t,i,t+1-i).
\]
This is the saturated row of \secref{rows}, anchored at the first
ray of the sector. At level 1 each path has one black vertex. For
larger \(t\) the two white ends have transverse coordinates
\((t+1,0)\) and \((1,t)\) in the sector. This choice of orientation
is the same at \textbf{all} levels and is used by \secref{routes}.

Each fan occupies exactly the black sites with that signed axial
coordinate greater than \(m\), and all needed whites with that
coordinate greater than \(m+1\). The unused whites there are the
axis vertex and two private neighbors per tip. The six regions are
disjoint. There remain twelve black edge midpoints, their twelve
white leaves, and sites in the eight open octants.

\subsubsection{The central triangular graph in each octant}

Represent a remaining interior black site of magnitudes
\((x,y,z)\) by \((m-x,m-y,m-z)\). For a white site use \(m+1\)
in place of \(m\). The resulting deficit triples are nonnegative.

\begin{itemize}
\item Black triples sum to \(m\), with the three pure triples removed.
\item White triples sum to \(m+1\), with the three pure triples removed.
\end{itemize}

A black triple may connect to a white triple by adding a unit
vector. This increments the other two physical magnitudes, a legal
step. Write \(A_{t,i}=(i,t-i,m-t)\) for black and
\(W_{t,i}=(i,t-i,m+1-t)\) for white. For \(1\le t<m\) the black
indices range from 0 to \(t\), and for \(t=m\) from 1 to \(m-1\).
White rows run from 1 to \(m+1\), with all indices except that
the last row runs from 1 to \(m\). The three options at \(A_{t,i}\)
are \(W_{t,i},W_{t+1,i},W_{t+1,i+1}\) when present.

\textbf{Passing from one row to the next.}

Begin with a path at each of \(W_{1,0},W_{1,1}\) consisting of
that vertex alone. At step \(t<p\) extend each current end \(W_{t,i}\)
through \(A_{t,i}\) to the next white row. Choose one index
\(b_{t+1}\) to skip there. Send \(i\) to \(i\) when \(i<b_{t+1}\)
and to \(i+1\) otherwise. Begin a new path at the skipped white.
This maintains exactly one path end at every site of the current
white row. The other end is the starting white of that path.

For rows \(2\le t<p-d\) set \(b_t=t\). For \(j=0,\ldots,d\) use
\[
              b_{p-d+j}=s_j=(j+1)(d+2).
\]
All are in range since \(s_d<p-d\). The increasing skipped indices
leave these last \(d+1\) starts at exactly indices \(s_j\) on row
\(p\). A path started on row \(b\) has \(p-b\) black sites so far.
Stop all paths except these last \(d+1\). The stopped ones have
at least \(d+1\) black sites.

\textbf{Turning the paths.}

Ordinarily the whole horizontal path would be
\[
         W_{p+1,0},A_{p,0},W_{p+1,1},\ldots,A_{p,p},W_{p+1,p+1}.
\]
For each \(i=s_j\) replace the edge from \(A_{p,i}\) to
\(W_{p+1,i+1}\) by one to \(W_{p,i}\). Thus each selected young
path attaches to the horizontal piece immediately to its left.
Even the path consisting of just one white is connected. Each
piece has only one such attachment. The black lengths of the
horizontal pieces are \(s_0+1\), then the \(d\) successive
differences \(s_j-s_{j-1}\), then \(p-s_d\). Each is greater
than \(d\). The attached lengths add \(d-j\) to piece \(j\)
for \(0\le j\le d\). This is why the final short starts can
all be used without introducing short completed paths.

For \(t=p+1,\ldots,m-1\), take the full horizontal path on
black row \(t\) and white row \(t+1\), of black length \(t+1\).
For \(t=m\) omit the two extreme black vertices and extreme
whites of this horizontal path. The remaining path goes from
\(W_{m+1,1}\) to \(W_{m+1,m}\) with \(m-1\) black sites. These
paths cover each specified vertex exactly once. All paths so
far have white ends.

\subsubsection{Midpoints and two black ends}

For each edge midpoint use the octant with positive missing
coordinate. In cyclic order starting with the missing coordinate,
append the midpoint \((0,m,m)\) and its white leaf \((0,m+1,m+1)\)
at the existing white endpoint \((1,m+1,m)\), using the appropriate
signs. This is legal because its deficit triple in that cyclic
order is \((m,0,1)\). In the three possible orders these endpoints
are \(W_{m,m}\), \(W_{m+1,1}\) and \(W_{1,0}\). The first two are
ends of horizontal paths and the third started on row 1.
Different midpoints use distinct endpoints.

In the all-positive octant only, split each of the two horizontal
paths at \(t=p+2,p+3\) into a white-to-white piece with
\(\lfloor(t+1)/2\rfloor\) black sites followed by a black-to-white
piece with the remaining black sites. Delete only the joining
edge. Use the latter pieces as first path and reversed last path
respectively. They are distinct from all midpoint attachments.
All four resulting pieces are longer than \(d\).

The black and white totals are \(4n^2+2\) and \(4n^2+16n\).
Every path except the two special ones has one more white than
black. Each special one has equal counts. Hence there are exactly
\(16n\) paths. Their sizes can be listed simply by building the
construction, which has quadratic size in \(n\).

\FloatBarrier
\Needspace{8\baselineskip}
\section{Simultaneous routing outside the octahedron}\label{routes}
\begin{lemma}[Prescribed joins]\label{lem:routes}
Use the parameters of \secref{fcc} and the surface paths of
\secref{fill}. Pair their white endpoints in any perfect matching.
Designate each pair short or long, with the sole condition that the
two ends of a short pair lie at the same tip at levels in \(2,\ldots,d\).
The pairs can be joined by vertex-disjoint paths of \(L_s\) or \(L_b\)
sites respectively, counting both ends. All internal sites have
radius strictly greater than \(n+2\).
\end{lemma}
\begin{proof}
There are \(16n-1\) pairs. We route short pairs in parallel planes
near their tips. Separate rays take the remaining ends to a larger
shell, where each long pair gets its own cube.

\subsection{Escape rays}

From every end increase its two largest absolute coordinates
by one per step, preserving signs. Break ties by smaller coordinate
index, using positive sign at zero. All starts have radius \(n+2\).
At positive time the two increased coordinates have strictly larger
magnitudes than the third. They can be identified and the time
subtracted to recover the starting point. Time itself is determined
by radius. Thus the rays are disjoint, and all positive times are
outside the filled body and surface.

Continue each long end for \(K\) steps. We use initial portions of
short rays as follows. At a given tip there are at most \(4(d-1)\)
short pairs, since there are four paths of each of \(d-1\) sizes.
Number the pairs locally starting at zero. Give pair \(j\) the value
\(H=H_0+8j\), a multiple of eight with \(H_0\le H<2H_0\).
In that tip's local coordinates stop both rays at the plane
\[
                         x=X=n+2+2H .
\]
For an end at level \(t\) this takes \(2H+t+1\) steps, less than \(K\).

\subsection{The occupied points in this plane}

At a height \(X\) the transverse coordinates
\(u=(y+z)/2,\ v=(y-z)/2\) are integers. Axial steps in the
\((u,v)\) grid are FCC steps at fixed \(x\). Write \(Q_R\) for
the square perimeter \(\max(|u|,|v|)=R\).
The level-\(t\) ends in question, for \(2\le t\le d\), project
to \(Q_R\) with \(R=H+t+1\). Specifically the eight points are
the four rotations by multiples of 90 degrees of
\[
                        (R,R),\qquad (R-1,R).
\]
Indeed next to the \(+y\) ray the two original transverse
possibilities are \((t+1,0)\) and \((t,-1)\). The ray increases
the first magnitude. The other pairs follow by the cyclic
orientation of the fan.

Only rays of this same fan can reach this plane by time \(K\).
Every other starting axial coordinate is at most \(m+1\), and
\(m+1+K<X\). At a level \(t>d\) the square radius exceeds
\(H+d+1\). At the tip and level 1 the square radii are \(H+1\)
and \(H+2\). In all cases the rays meeting the plane are at a
corner of a square of radius at least \(H+1\), or one grid step
from that corner along the perimeter. These statements also apply
to a ray that would have been stopped earlier, so we may reserve
the sites of all rays through time \(K\) while finding our joins.

\subsection{Two approaches to a vacant square}

Assign a corner \((R,R)\) to the right side, moving downward, and
\((R-1,R)\) to the top side, moving left. Rotate this convention
with the points. Equivalently, give each corner the side leading
clockwise from it, and every near-corner point the side on which
it lies. Along the assigned side move toward its middle until the
tangential coordinate has magnitude \(H/4\), keeping its sign.
Then move inward normally to \(Q_{H/2}\). There is one adjustment.
When both points have the same assigned side and the same tangent
sign, they have different radii. For the point at \textbf{larger} radius
use \(H/8\) in place of \(H/4\).

The first lateral step leaves the reserved corner positions without meeting
another reserved site. In particular the first step from \((R,R)\)
goes to \((R,R-1)\), which is free on this square. The radial part
has tangent magnitude at most \(H/4\) and stays far from all reserved
positions. The two approaches do not meet. On different sides they
stay in disjoint open side regions except possibly at their distinct
starting corners. On the same side, opposite signs separate them.
For equal signs the outer radial track passes strictly closer to
the middle than the end of the inner lateral track. Their landings
are distinct noncorner points.

Join the landings by a longer perimeter arc of \(Q_{H/2}\).
This arc has a full side. For opposite sides either arc has one,
and for equal or adjacent sides the arc staying just on those
sides is shorter than half the perimeter. The approaches avoid
the square except at their landings.

\subsection{Exact lengths and separation}

The two rays together use fewer than \(6H\) steps. The two
approaches together use fewer than \(6H\) since
\(R\le H+d+1<9H/8\) and each approach takes at most \(2R\).
The perimeter arc uses at most \(4H\) steps. Including the initial
site, the unpadded count is less than \(16H+1<L_s\).

On the middle half of a full side of the arc choose every other
edge, giving \(H/4\) disjoint edges. Replace such an edge by two
inward tracks of equal depth joined by a parallel edge at their
ends. Depths \(0,\ldots,H/4\) add any even number through \(H/2\)
per edge. These tracks are disjoint in the square interior and
miss its other sides. The total capacity \(H^2/8\) exceeds \(L_s\).
If one further site is required, use the first edge of the arc
away from the landing, keeping that edge out of the detours.
A step changing \(y,z\) by signs \(\epsilon,\eta\) can be replaced
by \((1,\epsilon,0),(-1,0,\eta)\) in tip coordinates. The new
site at \(X+1\) has transverse absolute sum at most \(H+1\).
It is inside the ray-free region since the rays reaching that
height have transverse sum at least \(2H+3\), also a direct
consequence of radius increasing twice as fast as axial height.

Different pairs at the same tip use different planes separated
by at least 16, and all the approaches and arcs avoid other rays.
At distinct tips the plane portions cannot meet since each has
its own signed axial coordinate above \(n+2\) and transverse
absolute sum at most \(2(H+d+1)\). All local sites are within
radius \(n+2+2K\). For the planes this follows from
\(X+1+2(H+d+1)<n+2+2K\). Only the long ends at time \(K\)
reach the outer radius.

\subsection{The long joins}

At this point the long ends are distinct sites of radius \(N+2\).
We give the general routing argument here for completeness. Given
any \(l\le16N-1\) pairs of distinct points at radius \(N+2\), we
can join each pair by a disjoint path otherwise outside the closed
ball. Each path can have any prescribed number of sites at least
\(40S\), where
\[
          B=N/2+2,\quad M=2l,\quad S=B+2+5(16N-1).
\]
We use \(40S\) exactly. The two initial rays add \(2K\) further
sites to give \(L_b\).

Use oblique coordinates
\[
       ((x-y+z)/2,(x+y-z)/2,(-x+y+z)/2).
\]
These identify FCC with \(\mathbb Z^3\) with steps the signed unit
vectors and differences of two distinct positive unit vectors.
The whole closed ball is strictly inside the oblique cube of
maximum norm \(B\). From each end, in the original cubic coordinates,
move repeatedly by \((\operatorname{sgn}x,\operatorname{sgn}y,0)\)
with positive sign at zero. These paths increase radius by two
at every step and are disjoint since the coordinate maps at fixed
time are strictly increasing. Stop at the first point of maximum
norm \(B\) in oblique coordinates. This takes at most \(2B\) steps
as some oblique coordinate changes by one at every step in a
fixed direction.

Call each stopping point a port. For each choose an incident face,
with signed outward normal and first and second tangent axes the next
two positive axes in cyclic order. Sort all ports by decreasing
first tangent coordinate, breaking ties arbitrarily. Port \(i\),
indexed from zero, travels along the normal to signed height
\(B+M+1+i\), increases the first tangent coordinate to \(B+M-i\),
then continues along its normal to the connection cube of radius
\(R_j=B+2M+2+j\) for its pair \(j\in\{0,\ldots,l-1\}\).

Until the final cube edges the normal is uniquely largest in
magnitude outside the initial cube, so distinct faces are separated.
On one face a lateral move cannot meet an earlier shifted track,
whose first tangent coordinate is strictly higher than its
destination. Later tracks still have first coordinate at most the
starting value, with different second coordinate in case of equality.
Lateral moves have distinct heights. Beyond all these shifts all
first tangent coordinates are distinct.

On the connection cube each port moves in its positive second
tangent direction until a cube edge is reached. The tracks are
separated by first tangent coordinates on the same face, including
from all normal paths going to later cubes. The two rim points are
different because the unique coordinate of magnitude less than
\(R_j\) has a port-specific value. Connect them by a simple path
on the twelve edges of this cube. Only the two tracks ending here
can meet this rim. All other rims have different radii.

Each arm uses at most \(2B\) steps to reach the port, at most
\(5S\) steps for both normal segments and the lateral shift, and
at most \(2S\) for its last track. The rim uses at most \(24S\).
Together that is at most \(4B+38S+1\) sites, at least two below
\(40S\) because \(2S\ge4B+3\). Take the first edge of one final
track. For a desired increment \(2a\) replace this edge by going
\(a\) units along the outward normal, crossing and coming back.
For \(2a+1\) write the normal as \(\pm e_i\) and the crossing step
as \(e_j\). When the normal is positive extend the first ray one
step farther, and when it is negative extend the second instead.
In either case the crossing is the legal step \(e_j-e_i\).
The extra sites retain that port's unique first tangent coordinate,
and second tangent magnitude at most \(B+1\). Hence they miss all
rims, all other routes and all other such extensions.
\end{proof}

The interior traversal, the surface paths and the positive-time
portions of the joins occupy disjoint regions. Concatenation in word
order now realizes the required fold. This proves
Proposition~\ref{prop:color}. Together with membership in NP
it completes the FCC case of Theorem~\ref{thm:main}.

\FloatBarrier
\Needspace{9\baselineskip}
\section{Formal verification and reproducibility}\label{verification}

The proofs above use two classical source problems. We also formalized
the reductions and membership arguments in Lean 4.36.0. The two
developments differ in where the machine-checked complexity argument
begins. We describe this distinction explicitly.

\subsection{Triangular lattice}
The source consists of unary tuples \((m,B,(a_i))\). Equal items retain
distinct indices. The reduction rejects malformed tuples by returning
a fixed negative query. For valid data, \texttt{TriHP.Input.reduction\_iff}
proves both implications in \secref{tri}. The namespace
\texttt{TriHP.Cost} contains \texttt{polynomial\_reduction} for the total
map and \texttt{hp\_in\_np} for the unrestricted decision problem.
Both are unconditional. The final theorem
\texttt{triangular\_hp\_np\_complete} has the explicit premise that the
specified unary 3-Partition language is NP-hard.

The formal cost model uses fixed programs on typed data. Ordinary
integers have unary size, thresholds have a sign and binary magnitude,
and lists carry a tag per entry and a terminator. For a primitive
acting on \(x\) with result \(y\) the charge is
\((1+|x|+|y|)^2\) in these sizes. Composition, pairing, mapping and
iteration charge all calls, including copies of the environment for a
map. Literals are fixed independently of the input. Thus a polynomial
budget bounds both the number of calls and the size of every intermediate
value. Each primitive can be implemented on tapes by a polynomial
number of scans and copies. In particular the verifier converts the
unary score to binary before comparing it with the input threshold.

Conversely, represent a tape by two lists and implement the finite
transition table by tests. Reading and removing a list head can use
indexed access and a map over the remaining indices. Compute a
polynomial clock by unary additions and multiplications, iterate
the transition that many times and let halted states repeat. Each
step adds only a bounded number of tape cells, so even copying the
lists at every step costs polynomial time overall. This simulates
a polynomial reduction on binary inputs with unary tuples as output.
The model comparison and the classical hardness of unary
3-Partition~\cite{gj,gjbook} are the two steps supplied outside Lean.

\subsection{Face-centered cubic lattice}
The FCC formalization starts from the Cook--Levin theorem for 3-SAT
in the pinned \texttt{NPComplete} library~\cite{npcomplete}. It proves
the polynomial-time reduction and the certificate verifier in that
library's Turing-machine model. For clarity, the step from a formula
to the graph in \secref{fcc} works as follows.

In a three-coloring, start with a triangle whose colors we call false,
true and spare. Connect the two literals of each variable to one
another and to the spare vertex. A gate with inputs \(x,y\) and output
\(z\) adds a triangle on \(a,b,z\) and edges \(ax,by\), with \(a,b\)
fresh. If \(x,y\) have the same color, \(z\) must have that color.
If they differ, fix any color for \(z\). Of the two orders for the
remaining colors on \(a,b\), at least one avoids both forbidden
colors. Indeed if both forbiddances matter, they exclude the same
ordering. For a clause
with literals \(x,y,z\), use a fresh signal \(s\) and gates
\((x,y,s)\), \((s,z,\mathrm{true})\). Three false literals are impossible.
For a satisfied clause choose \(s\) to be the disjunction of the first
two literals. Thus the graph is three-colorable exactly when the formula
is satisfiable. The universal triangle in \secref{fcc} then gives
six-colorability. The full reduction needs no graph-hardness premise.

For natural thresholds the tape encodes H by \(11\), P by \(10\),
the end of the word by \(0\) and the magnitude in binary, low bit first
with zero represented by the empty suffix. The signed version prefixes
a sign bit. A negative threshold is equivalent to zero since every
word has a fold of nonnegative score. A certificate uses six bits per step, one positive and one
negative indicator for each coordinate. The verifier checks the decoded
walk. The theorems \texttt{FccComplexity.signed\_complete} and
\texttt{restricted\_complete} have no hypotheses. The latter quantifies
over a subtype of words, with no proof of the restriction or gap data
on the tape. The language convention for invalid words follows from
the scan in \secref{intro}. A second specification, \texttt{StatementAudit},
uses squared distance two directly and proves equality with the
direction-based predicate. Both formulations cover unrestricted
translations and the empty word on the full domain.

\subsection{Independent kernel and statement checks}
Each project has an axiom audit covering its own declarations. We also
rebuilt the project modules in isolation and exported the transitive
dependencies of fifteen selected results per lattice. The two counts
of declarations in each row have different scopes. The exports include imported
dependencies and can omit unused project lemmas.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Lattice & Project declarations & Selected results & Exported declarations\\
\midrule
Triangular & 3,453 & 15 & 11,919\\
FCC & 5,598 & 15 & 32,875\\
\bottomrule
\end{tabular}
\end{center}

Nanoda 0.4.17 checked both exports with hard failure on any axiom
outside \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Lake Comparator~\cite{lean} matched each set of
statements to a separately built reference, with no definition holes.
Its sandboxed runs of Nanoda and the Lean kernel accepted both
solutions. On each lattice it rejected two modified references, one
counting consecutive HH pairs and one asking only for NP membership.
These tests check the exported proofs against the stated definitions.
The reference specifications were prepared with access to the proofs.
Judging their agreement with the intended problem remains a matter
for mathematical review.

One check on the scoring convention is \(HHH\). Only its first
and last letters can score. Both lattices realize that contact,
using \((0,0),(1,0),(1,1)\) in the plane and
\((0,0,0),(1,1,0),(1,0,1)\) on FCC. The optimum is one.

\subsection{Reproduction}
The separate proof archive \texttt{hp-folding-lean.zip} contains
the triangular project at revision \texttt{9e207f158bef} and the
FCC project at \texttt{f2b70ecb5f94}, with their manifests, reference
statements and logs. Its SHA-256 digest is
\begin{center}
\small\ttfamily b5cc9a9b29e0f7c1fe2dcc2891ed7cdd5212ad4650f9f1547fdf65f97e4cb286
\end{center}
In each of \texttt{HP2D/Lean} and \texttt{HP3D/Hardness/Lean}, run
\texttt{lake exe cache get} to obtain the dependencies, then
\texttt{python3 Validation/replay.py} for a clean build and strict
Nanoda check. The script verifies the source files by hash and
builds the reference separately. On Linux with unprivileged
Bubblewrap, pass the resulting export directory as the argument to
\texttt{sh Validation/compare.sh} in the corresponding project.
The archive's README gives the full procedure. Reproduction depends
on the pinned toolchain and the build and export scripts. No step
requires enumerating folds or writing out the large words produced
by the reductions.

\clearpage
\phantomsection\label{sec:ai}
\addcontentsline{toc}{section}{AI contribution and recorded time}
\section*{AI contribution and recorded time}
\markboth{AI contribution and recorded time}{}
\textbf{Research direction.}
Serafim Batzoglou selected the two hardness questions for the binary
HP model, directed attention to the square and simple cubic hardness
proofs, and requested machine verification, independent kernel checks
and a combined manuscript. The planar problem is also explicitly
posed in~\cite{demaine}. Earlier work on approximation algorithms for
these lattices provided context for the questions.

\textbf{Proofs and writing.}
GPT 6.3 Astra, working in OpenAI Codex, developed the reductions
and their mathematical proofs. For the triangular lattice this included
the use of boundary saturation to encode bins, the sequence of visits
that permits arbitrary item order, and the exact-length paths on both
sides of the boundary. For FCC this included the marked boundary
inequality and its equality case, the forced multiplicities near the
six tips, the coloring construction and the simultaneous routing of
the connecting paths. The system also searched the literature, carried
out computational checks, and prepared the drafts, figures and
combined exposition.

\textbf{Formalization and checks.}
The system wrote the two Lean developments using the libraries
described in \secref{verification}, prepared the comparison statements
and the deliberately altered tests, and ran the builds, audits and
kernel checks. The independent implementations of the kernels check
formal deductions. They do not evaluate the choice of definitions,
the correspondence between the prose and the code, or the prior
literature.

\subsection*{How the time was measured}
The table gives the durations recorded by Codex for the proof work
through the first combined manuscript on 17 December 2026. Each row
sums the durations of the relevant turns, including time spent running
tools. Times are rounded to the nearest second.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Task & Hours, minutes, seconds\\
\midrule
FCC proof, checks and first draft & \(0{:}43{:}05\)\\
FCC Lean formalization & \(3{:}39{:}36\)\\
Triangular proof, checks and first draft & \(0{:}31{:}36\)\\
Triangular Lean formalization & \(1{:}49{:}21\)\\
Triangular independent validation & \(0{:}13{:}54\)\\
FCC independent validation and first combined draft & \(0{:}22{:}47\)\\
\midrule
\textbf{Total recorded duration} & \(\mathbf{7{:}20{:}19}\)\\
\bottomrule
\end{tabular}
\end{center}

Work on the two lattices overlapped. The elapsed time from the
start of the FCC proof search to completion of the first joint
manuscript was \(5\) hours \(49\) minutes \(2\) seconds, including
pauses. The shared initial FCC work is counted once. The table
excludes earlier approximation research, brief coordination exchanges,
the subsequent revision for Hexagon and human reading time. These
durations measure sessions and include waiting for computations.
They cannot be interpreted as processor time or model inference time.

\clearpage
\phantomsection

\end{document}